\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{cite}
\usepackage{enumerate,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=156mm,textheight=244mm,centering]{geometry}
\usepackage[
colorlinks=true,
linkcolor=blue,
citecolor=black,
urlcolor=black,
]{hyperref}

\hypersetup{pdftitle={The Lipschitz diameter of the isomorphism class of a Banach space},
  pdfauthor={Gang Cai, Chenhao Gao, Jinghao Huang, and Longfa Sun},
  pdfsubject={Johnson and Odell, Problem 11},
  pdfkeywords={Lipschitz distance, Banach-Mazur distance, equivalent norms, finite cotype, local unconditional structure}}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.7\linespacing\@plus.25\linespacing}{.3\linespacing}%
  {\normalfont\bfseries\raggedright}}
\makeatother

\numberwithin{equation}{section}
\newcommand{\byeq}[2]{\overset{\text{\scriptsize\eqref{#1}}}{#2}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\cN}{\mathcal N}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\bl}{b_{\mathrm{Lip}}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\el}{\lambda_{\mathrm{Lip}}}
\newcommand{\EL}{\Lambda_{\mathrm{Lip}}}
\newcommand{\spancl}{\overline{\operatorname{span}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}

\title[The Lipschitz diameter of an isomorphism class]{The Lipschitz diameter of the isomorphism class of a Banach space}

\author[Gang Cai]{Gang Cai}
\address[G. Cai]{School of Mathematical Sciences, Chongqing Normal University,
Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\author[Chenhao Gao]{Chenhao Gao}
\address[C. Gao]{Institute for Advanced Study in Mathematics, Harbin Institute of Technology,\newline
Harbin 150001, China}
\email{chenhao.gao@stu.hit.edu.cn}

\author[Jinghao Huang]{Jinghao Huang}
\address[J. Huang]{Institute for Advanced Study in Mathematics, Harbin Institute of Technology,\newline
Harbin 150001, China}
\email{jinghao.huang@hit.edu.cn}

\author[Longfa Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology,
School of Mathematics and Physics, North China Electric Power University,
Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\thanks{Gang Cai was supported by the National Natural Science Foundation of China
(Grant No.~12571141) and the \mbox{Natural} Science Foundation of Chongqing
(Grant No.~\mbox{CSTB2026NSCQ-GPX308}). Jinghao Huang was supported by the
\mbox{National} Natural Science Foundation of China (Grant Nos.~12031004, 12301160,
12471134 and~12671159). Longfa Sun was \mbox{supported} by the Fundamental Research
Funds for the Central Universities (Grant No.~2025MS178).}

\date{}

\begin{document}
\raggedbottom

\begin{abstract}
We prove that for every separable infinite-dimensional Banach space
$X$ and every $K>1$ there is an equivalent norm $N$ on $X$ such that
the Lipschitz distance between $X$ and $(X,N)$ is greater than $K$.
Thus the isomorphism class of $X$ has infinite Lipschitz diameter.
This answers both parts of Problem~11 of Johnson and Odell
(Ann. of Math., 2005) in the affirmative.
\end{abstract}
\maketitle
\widowpenalty=4000
\clubpenalty=4000

\section{Introduction}\label{sec:intro}

Throughout this paper, all Banach spaces are real and all isomorphisms
between Banach spaces are linear. For isomorphic Banach spaces $X$ and $Y$, let
\[
 d(X,Y)=\inf\{\|T\|\|T^{-1}\|:T:X\to Y
                  \text{ is an isomorphism onto }Y\}
\]
denote their Banach--Mazur distance. Answering a question of
Sch\"affer, Johnson and Odell \cite[Main Theorem, p.~424]{JO} proved
that $\sup_{Y,Z\cong X}d(Y,Z)=\infty$ for every separable
infinite-dimensional Banach space $X$. Since
$d(Y,Z)\le d(Y,X)d(X,Z)$ whenever $Y,Z\cong X$, it follows that
\[
                 \sup_{Y\cong X}d(X,Y)=\infty.
\]
\subsection{The Lipschitz distance}
Let $M$ and $Y$ be metric spaces. A map $F:M\to Y$ is called a
\emph{bi-Lipschitz embedding} if there are constants $0<a\le b<\infty$
such that
\[
 a\,d_M(x,y)\le d_Y(F(x),F(y))\le b\,d_M(x,y)
                         \qquad(x,y\in M).
\]
In this case we say that $F$ has \emph{bounds} $a,b$. We denote by
$\Lip(F)$ the Lipschitz constant of $F$. If $|M|\ge2$, the
\emph{distortion} of $F$ is given by
\[
 \dist(F)=\Lip(F)\Lip(F^{-1}),
\]
where $F^{-1}$ is defined on $F(M)$. We put $\dist(F)=1$ if $|M|\le1$.
The Lipschitz distance between $M$ and $Y$ is defined by
\[
 d_{\mathrm L}(M,Y)=\inf\{\dist(F):F:M\to Y
                     \text{ is a bi-Lipschitz bijection}\},
\]
where $\inf\varnothing=\infty$.
For nonzero isomorphic Banach spaces $X$ and $Y$, we have
\[
                    d_{\mathrm L}(X,Y)\le d(X,Y).
\]
This inequality gives no lower bound for $d_{\mathrm L}(X,Y)$
in terms of $d(X,Y)$. Johnson and Odell asked the following question.

\Needspace{6\baselineskip}
\begin{problem}\label{prob:distance}
\cite[Problem~11, p.~435]{JO}
Let $X$ be a separable Banach space. Suppose that there is a constant
$K<\infty$ such that $d_{\mathrm L}(X,Y)<K$ for every Banach space
$Y$ isomorphic to $X$. Must $X$ be finite dimensional? Does the same
conclusion hold if the inequality is assumed for every Banach space
$Y$ bi-Lipschitz equivalent to $X$?
\end{problem}

Johnson and Odell \cite[p.~435]{JO} observed that the answer is
affirmative for $X=c_0$. Indeed, by a result of Godefroy, Kalton and
Lancien \cite[Proposition~3.2]{GKL} (see Remark~\ref{rem:onto}),
for every $K>1$ there is a constant $K'<\infty$ such that
\[
              d_{\mathrm L}(c_0,Y)<K
              \quad\Longrightarrow\quad d(c_0,Y)\le K'.
\]
A uniform bound for $d_{\mathrm L}(c_0,Y)$
over all isomorphs $Y$ of $c_0$ would therefore contradict the theorem
of Johnson and Odell.

\Needspace{6\baselineskip}
\subsection{Main results}
Since every isomorph of $X$ is bi-Lipschitz equivalent to $X$, it
suffices to answer the first question in Problem~\ref{prob:distance}
in the affirmative. Moreover, every isomorph of $X$ is linearly
isometric to $X_N:=(X,N)$ for some equivalent norm $N$ on $X$.
Our main result is the following.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:JO11}
Let $X$ be a separable infinite-dimensional real Banach space. For every $K>1$ there exists an
equivalent norm $N$ on $X$ such that
\[
 d_{\mathrm L}(X,X_N)>K.
\]
In particular, the isomorphism class of $X$ has infinite Lipschitz diameter.
\end{theorem}

The assumption that the maps are onto is essential. Indeed,
by a theorem of Kalton and Lancien \cite[Theorem~2.8]{KL}, for every
equivalent norm $N$ on $c_0$ there is a bi-Lipschitz embedding of
$(c_0,N)$ into $c_0$ with distortion at most $2$. By Theorem~\ref{thm:JO11},
no uniform bound on the distortion is possible if the embeddings
are required to be onto.

For a separable infinite-dimensional Banach space $X$ with the
Radon--Nikod\'ym property we obtain a stronger conclusion. Given
$K>1$, one can choose $N$ so that every bi-Lipschitz embedding of
$X_N$ into $X$ has distortion greater than $K$
(Proposition~\ref{prop:RNP}). In Section~\ref{sec:prelim} we prove
this assertion for embeddings
using the linearization theorem of Heinrich and Mankiewicz \cite[Theorem~1.3]{HM}
and the theorem of Johnson and Odell \cite[Theorem~7, p.~429]{JO} on elastic
Banach spaces. In particular, if $\dim(X^{**}/X)<\infty$, then
$X^{**}$ is a separable dual space and $X$ has the Radon--Nikod\'ym
property, so Proposition~\ref{prop:RNP} applies.

Suppose now that $\dim(X^{**}/X)=\infty$. In
Section~\ref{sec:truncations} we construct equivalent norms on the
domain and the range. If the Lipschitz diameter were finite, we could
choose bi-Lipschitz bijections between these renormings with uniformly
bounded distortion. The bijections and their inverses would yield
approximate liftings of sparse grid points in the unit ball of $c_0$.
In Section~\ref{sec:questions} we show that the accuracy of these
liftings is incompatible with the bound on their oscillation at
neighboring points, completing the proof of Theorem~\ref{thm:JO11}.

Can one obtain quantitative lower bounds for $d_{\mathrm L}(X,X_N)$
by prescribing $N$ on a finite-dimensional subspace of $X$? In
Section~\ref{sec:quantdiam} we do so when $X$ or $X^*$ has finite
cotype, or when $X$ has local unconditional structure. These estimates
do not require separability.

\Needspace{9\baselineskip}
\section{Preliminaries}\label{sec:prelim}

We write $Y\cong X$ if $Y$ and $X$ are linearly isomorphic. A \emph{linear embedding} is a bounded
linear operator that is bounded below. A \emph{linear copy} of $X$ in $Y$ is a closed subspace of $Y$
isomorphic to $X$. We use the notation
\[
 \N:=\{1,2,\ldots\},\quad [\N]^k:=\{A\subseteq\N:|A|=k\}\quad(k\in\N).
\]
For a countable set $I$, we equip
\[
 c_0(I):=\bigl\{u\in\R^I:
    \#\{i\in I:|u_i|\ge\eta\}<\infty\text{ for every }\eta>0\bigr\}
\]
with the supremum norm. We write $c_0:=c_0(\N)$ and denote by $c_{00}$ the subspace of finitely
supported sequences. We denote by $B_X$ the closed
unit ball of $X$ and by $(e_i)$ the canonical unit vectors of $c_0$. For a
sequence $a=(a_i)$ we put $\supp a=\{i:a_i\ne0\}$.

\Needspace{7\baselineskip}
\subsection{Lipschitz embeddings and elasticity}

For a map $F:M\to Y$ between metric spaces, we put
\[
 \Lip(F):=\sup_{x\ne y}\frac{d_Y(F(x),F(y))}{d_M(x,y)}
 \quad (|M|\ge2)
\]
and $\Lip(F):=0$ if $|M|\le1$. Thus $F$ is a bi-Lipschitz embedding
if and only if it is injective and both $F$ and $F^{-1}:F(M)\to M$
are Lipschitz. If $F$ has bounds $a,b$ and $|M|\ge2$, then
\[
 a\le\frac{1}{\Lip(F^{-1})}
   =\inf_{x\ne y}\frac{d_Y(F(x),F(y))}{d_M(x,y)}
   \le\Lip(F)\le b.
\]
Hence $1\le\dist(F)\le b/a$, also when $|M|\le1$.
Taking the infimum over all bi-Lipschitz embeddings of $M$ into $Y$,
we obtain the quantity
\[
 \bl(M,Y):=\inf_{F:M\hookrightarrow Y}\dist(F)
          =\inf_{A\subseteq Y}d_{\mathrm L}(M,A).
\]

For a Banach space $X$ we put
\[
 \cN(X):=\{N:N\text{ is a norm on }X\text{ equivalent to }\norm{\cdot}_X\},
 \quad X_N:=(X,N)\quad(N\in\cN(X)).
\]
If $A:X\to Y$ is a linear isomorphism, then $N(x):=\norm{Ax}_Y$ defines a norm in $\cN(X)$ for which
$A:X_N\to Y$ is a surjective isometry. We can therefore compute the elasticity constant of a fixed
target and the supremum of these constants over its isomorphism class using only equivalent norms on
$X$.
\begin{align}
 \el(X)&:=\sup_{Y\cong X}\bl(Y,X)
     =\sup_{M\in\cN(X)}\bl(X_M,X),\label{eq:lambda}\\
 \EL(X)&:=\sup_{Y,Z\cong X}\bl(Y,Z)
     =\sup_{M,N\in\cN(X)}\bl(X_M,X_N)
     =\sup_{N\in\cN(X)}\el(X_N).\label{eq:elastic}
\end{align}
Recall that $X$ is \emph{linearly $K$-elastic} if, whenever a Banach space
$Y$ embeds linearly into $X$, there is a linear embedding $T:Y\to X$ such that
\[
          \norm{T}\,\norm{T^{-1}:T(Y)\to Y}\le K.
\]
We say that $X$ is \emph{linearly elastic} if it is linearly $K$-elastic
for some $K<\infty$.

Following Johnson and Odell \cite[p.~434]{JO}, we say that $X$
is \emph{Lipschitz $K$-elastic} if, for every $Y\cong X$, there is a subset $A$ of $X$ with $d_{\mathrm
L}(Y,A)\le K$. We call $X$
\emph{Lipschitz elastic} if it is Lipschitz $K$-elastic for some $K<\infty$.
We do not assume that the infimum defining $\bl(Y,X)$ is attained.
For this reason, we record the precise inequalities
\[
 \el(X)<K\ \Longrightarrow\
 X\text{ is Lipschitz }K\text{-elastic}
 \ \Longrightarrow\ \el(X)\le K.
\]
Indeed, if $\el(X)<K$, then for each $Y\cong X$ we can choose a bi-Lipschitz embedding $F:Y\to X$ with
\[
 d_{\mathrm L}(Y,F(Y))\le\dist(F)<K.
\]
For the second implication, suppose that $X$ is Lipschitz $K$-elastic. Then for each
$Y\cong X$ there is a subset $A\subseteq X$ such that
\[
 \bl(Y,X)\le d_{\mathrm L}(Y,A)\le K.
\]
Taking the supremum over $Y$ yields $\el(X)\le K$. Hence $X$ is Lipschitz elastic if and only if
$\el(X)<\infty$. Applying both implications to $X_N$ for each $N\in\cN(X)$ and
using the identity $\EL(X)=\sup_{N\in\cN(X)}\el(X_N)$ in \eqref{eq:elastic}, we obtain
\[
 \EL(X)<K\ \Longrightarrow\
 X_N\text{ is Lipschitz }K\text{-elastic for every } N\in\cN(X)
 \ \Longrightarrow\ \EL(X)\le K.
\]
In particular, the existence of a common constant is equivalent to $\EL(X)<\infty$.

For bi-Lipschitz bijections, we define
\begin{equation}\label{eq:radius}
 R_{\mathrm L}(X):=\sup_{N\in\cN(X)} d_{\mathrm L}(X,X_N).
\end{equation}
Since $d_{\mathrm L}$ is symmetric, for every $N\in\cN(X)$
\[
 \bl(X_N,X)\le d_{\mathrm L}(X_N,X)=d_{\mathrm L}(X,X_N).
\]
Hence $\el(X)\le R_{\mathrm L}(X)=\sup_{Y\cong X}d_{\mathrm L}(X,Y)$.

By the theorem of Kalton and Lancien \cite[Theorem~2.8]{KL}, every renorming of $c_0$ embeds into
$c_0$ with distortion at most $2$. We extend this estimate to pairs
of renormings of a separable space containing $c_0$. More precisely,
if $Y$ is separable and contains a linear copy of $c_0$, then
\begin{equation}\label{eq:c0upper}
             \EL(Y)\le2.
\end{equation}
Indeed, let $M,N\in\cN(Y)$ and $\eta>0$. By
\cite[Theorem~2.8]{KL}, there is a bi-Lipschitz embedding
$f:Y_M\to c_0$ with $\dist(f)\le2$. Let $S:c_0\to Y$ be a linear
isomorphism onto a subspace of $Y$. Since $N$ is equivalent to the
original norm on $Y$, the formula $p(x):=N(Sx)$ defines a norm on
$c_0$ equivalent to $\norm{\cdot}_\infty$. Choose
$0<\delta<\eta/(1+\eta)$. Applying James's nondistortion lemma
\cite[Lemma~2.2, p.~548]{J} to $(c_0,p)$
(see also \cite[Exercise~5.42, p.~275]{FHHMZ}), we obtain a sequence
$(u_i)$ in the unit ball of $(c_0,p)$ such that
\[
 (1-\delta)\norm{a}_\infty
 < p\Big(\sum_i a_i u_i\Big)\le\norm{a}_\infty
 \qquad(0\ne a=(a_i)\in c_{00}).
\]
The upper estimate and the completeness of $(c_0,p)$ imply that the
map $a\mapsto\sum_i a_i u_i$ on $c_{00}$ extends uniquely to a bounded
linear operator $U:c_0\to(c_0,p)$. Applying the estimates to the
truncations of $a\in c_0$ and passing to the limit, we obtain
\[
 (1-\delta)\norm{a}_\infty\le p(Ua)\le\norm{a}_\infty
 \qquad(a\in c_0).
\]
In particular, $U$ is bounded below, so $E:=U(c_0)$ is closed in
$(c_0,p)$ and $U$ is an isomorphism of $c_0$ onto $E$. Since
$S$ maps $(c_0,p)$ isometrically into $Y_N$, the linear embedding
$T:=S\circ U:c_0\to Y_N$ satisfies
$\norm{T}\norm{T^{-1}}=\norm{U}\norm{U^{-1}}\le(1-\delta)^{-1}<1+\eta$.
Hence
\[
 \bl(Y_M,Y_N)\le\dist(T\circ f)
 \le\|T\|\|T^{-1}\|\dist(f)<2(1+\eta).
\]
Taking the supremum over $M,N$ and letting $\eta\downarrow0$ proves
\eqref{eq:c0upper}.

\Needspace{7\baselineskip}
\subsection{Extension of equivalent norms}

Johnson and Odell \cite[Lemma~2, p.~425]{JO} attribute the norm
extension principle to Pe\l czy\'nski \cite[Proposition~1, pp.~211--212]{Pe}. We use the following
quantitative form of this principle to compute $\el(X)$ in terms of
all Banach spaces that embed linearly into $X$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:normextension}
Let $X$ be a Banach space.
\begin{enumerate}
\item[\textup{(i)}] Let $E$ be a closed subspace of $X$ and $p$ a norm on $E$ such that
\[
 a\norm{e}\le p(e)\le C\norm{e}\quad(e\in E),\quad 0<a\le C.
\]
Then the function
\[
 N(x):=\inf_{e\in E}\bigl(p(e)+C\norm{x-e}\bigr)
\]
is a norm on $X$ that extends $p$ and satisfies
\[
 a\norm{x}\le N(x)\le C\norm{x}\quad(x\in X).
\]
\item[\textup{(ii)}] The Lipschitz elasticity constant of $X$ satisfies
\[
 \el(X)=\sup\{\bl(Y,X):Y\text{ embeds linearly into } X\}.
\]
\end{enumerate}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
For \textup{(i)}, let $x\in X$ and $t\in\R\setminus\{0\}$. Since $tE=E$, we have
\[
 N(tx)=\inf_{f\in E}\{p(tf)+C\norm{tx-tf}\}
      =|t|\inf_{f\in E}\{p(f)+C\norm{x-f}\}=|t|N(x).
\]
Taking $e=0$ in the definition of $N(0)$ gives $N(0)=0$. For $x,y\in X$ and $e,f\in E$,
\begin{align*}
 N(x+y)\le&\,p(e+f)+C\norm{(x-e)+(y-f)}\\
 \le&\,p(e)+C\norm{x-e}+p(f)+C\norm{y-f}.
\end{align*}
Taking the infima over $e$ and $f$ separately gives $N(x+y)\le N(x)+N(y)$.
Since $a\le C$ and $p(e)\ge a\norm{e}$, the triangle inequality gives the lower bound below.
For the upper bound take $e=0$. Thus
\[
 a\norm{x}\le\inf_{e\in E}\bigl(a\norm{e}+a\norm{x-e}\bigr)
 \le N(x)\le C\norm{x}.
\]
In particular, $N$ is an equivalent norm. If $x\in E$, then
\[
 p(x)\le p(e)+p(x-e)\le p(e)+C\norm{x-e}\qquad(e\in E).
\]
The choice $e=x$ gives equality throughout, whence $N(x)=p(x)$.

For \textup{(ii)}, suppose $T:Y\to X$ is a linear embedding. Choose $0<b\le d$ with
$b\norm{y}_Y\le\norm{Ty}_X\le d\norm{y}_Y$ for all $y\in Y$. Then $E=T(Y)$ is closed and
\[
 d^{-1}\norm{Ty}_X\le p(Ty):=\norm{y}_Y\le b^{-1}\norm{Ty}_X.
\]
Apply \textup{(i)} with $a=d^{-1}$ and $C=b^{-1}$ to extend $p$ to a norm $N\in\cN(X)$.
For $y,y'\in Y$,
\[
 N(Ty-Ty')=p(T(y-y'))=\norm{y-y'}_Y.
\]
Thus $T$ identifies $Y$ isometrically with a subspace of $X_N$. For every bi-Lipschitz
embedding $F:X_N\to X$, restricting $F$ to this subspace gives
$\dist(F\circ T)\le\dist(F)$. Taking the infimum over $F$ yields
\[
 \bl(Y,X)\le\inf_{F:X_N\hookrightarrow X}\dist(F)
          =\bl(X_N,X)\byeq{eq:lambda}{\le}\el(X).
\]
Taking the supremum over all $Y$ that embed linearly into $X$, we obtain the
inequality $\geq$ in \textup{(ii)}. For the reverse inequality, every space $Y$
isomorphic to $X$ embeds linearly into $X$. Hence
\[
 \el(X)=\sup_{Y\cong X}\bl(Y,X)
 \le\sup\{\bl(Y,X):Y\text{ embeds linearly into }X\}.
\]
Combining the two inequalities gives \textup{(ii)}.
This completes the proof of Lemma~\ref{lem:normextension}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Spaces with the Radon--Nikod\'ym property}

Let $X$ be a separable infinite-dimensional Banach space. By
\eqref{eq:radius}, Theorem~\ref{thm:JO11} amounts to showing that
\[
 R_{\mathrm L}(X)=\infty.
\]
Since $\el(X)\le R_{\mathrm L}(X)$, it suffices to prove that
$\el(X)=\infty$. We do so under the assumption that $X$ has the
Radon--Nikod\'ym property (RNP).

Recall the following characterization of the RNP \cite[p.~11]{KaltonSurvey}. A Banach space $Y$ has the
RNP if and only if every Lipschitz map $g:[0,1]\to Y$ satisfies
\[
 \lim_{h\to0}\frac{g(t+h)-g(t)}{h}
 \quad\text{exists in norm for almost every $t\in(0,1)$.}
\]
In particular, the RNP passes to closed subspaces, since the difference quotients and their norm limits
lie in the subspace. Every reflexive space and every separable dual space has the RNP
\cite[p.~11]{KaltonSurvey}. We first use the RNP to pass from Lipschitz embeddings into $X$ to linear
embeddings.

\Needspace{14\baselineskip}
\begin{proposition}\label{prop:RNP}
Let $X$ be a separable infinite-dimensional Banach space with the Radon--Nikod\'ym property. Then
\[
 \el(X)=\infty.
\]
In particular, a separable infinite-dimensional Lipschitz elastic space is nonreflexive.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}
Suppose, to the contrary, that $\el(X)<\infty$, and fix $D>\el(X)$. For each nonzero Banach
space $Y$ which embeds linearly into $X$, Lemma~\ref{lem:normextension}\textup{(ii)} gives
\[
 \inf_{f:Y\hookrightarrow X}\dist(f)=\bl(Y,X)\leq\el(X)<D,
\]
where $f$ ranges over the bi-Lipschitz embeddings. Choose such an $f$ with $\dist(f)<D$.
Putting $a:=1/\Lip(f^{-1})$ and $b:=\Lip(f)$, we have $b/a=\dist(f)<D$ and
\[
 a\norm{u-v}\leq\norm{f(u)-f(v)}\leq b\norm{u-v}
 \quad(u,v\in Y).
\]
To pass from $f$ to a linear embedding with the same bounds, we follow
the argument of Heinrich and Mankiewicz \cite[Theorem~1.3]{HM}
(see also \cite[Theorem~2.4]{KaltonSurvey}). Since $Y$ is isomorphic to
a subspace of the separable space $X$, it is separable. The range space
$X$ has the RNP. Hence, by \cite[Theorem~2.3]{KaltonSurvey}, the set
of points at which $f$ fails to be G\^ateaux differentiable is Haar null
in $Y$. This set cannot be all of $Y$, since every translate of $Y$ has
measure one for every probability measure on $Y$. Choose a point
$y_0\in Y$ at which $f$ is G\^ateaux differentiable. Then
$T:=Df(y_0):Y\to X$ is a bounded linear operator and
\[
 Th=\lim_{t\to0}\frac{f(y_0+th)-f(y_0)}{t}
 \quad(h\in Y),
\]
where the limit is in norm. For $h\in Y$ and $t\ne0$, taking $u=y_0+th$ and $v=y_0$ in
the bounds for $f$ and dividing by $|t|$ gives
\[
 a\norm{h}\leq\frac{\norm{f(y_0+th)-f(y_0)}}{|t|}\leq b\norm{h}.
\]
Letting $t\to0$ and using the continuity of the norm, we have
\[
 a\norm{h}\leq
 \lim_{t\to0}\left\|\frac{f(y_0+th)-f(y_0)}{t}\right\|
 =\norm{Th}\leq b\norm{h}
 \quad(h\in Y).
\]
The lower bound gives injectivity. If $(Th_n)$ is Cauchy, then
$\norm{h_n-h_m}\leq a^{-1}\norm{Th_n-Th_m}$, so $(h_n)$ converges to some $h\in Y$.
Hence $Th_n\to Th$ and $T(Y)$ is closed. The two bounds give
\[
 \norm{T}\,\norm{T^{-1}:T(Y)\to Y}\leq b\,a^{-1}=\dist(f)<D.
\]
Thus $Y$ embeds linearly into $X$ with distortion less than $D$.

Although $f$ and $T$ may depend on $Y$, the constant $D$ was fixed before
choosing $Y$. The case $Y=\{0\}$ is immediate. Thus $X$ is linearly
$D$-elastic. Since $X$ is separable and infinite dimensional, the theorem of Johnson and Odell \cite[Theorem~7, p.~429]{JO} gives a
linear embedding $S:c_0\to X$. To see directly why this contradicts the RNP, consider the curve
\[
 g(t):=\bigl(2^{-j}\sin(2^j t)\bigr)_{j\geq1}
       \quad(0\leq t\leq1).
\]
This curve takes values in $c_0$ since $|g(t)_j|\leq2^{-j}$. By the mean value theorem,
\[
 |g(t)_j-g(s)_j|\leq |t-s|\quad(j\geq1).
\]
Taking the supremum over $j$ and using the boundedness of $S$ gives
$\norm{Sg(t)-Sg(s)}\leq\norm{S}\norm{g(t)-g(s)}_\infty\leq\norm{S}|t-s|$.
If $S\circ g$ were differentiable at $t\in(0,1)$, its derivative would belong to the closed
subspace $S(c_0)$. Applying the bounded inverse $S^{-1}:S(c_0)\to c_0$ to the difference
quotients would give $g'(t)=S^{-1}(S\circ g)'(t)$ in $c_0$. Evaluating the $j$th coordinate yields
\[
 (g'(t))_j=\lim_{h\to0}\frac{\sin(2^j(t+h))-\sin(2^jt)}{2^jh}
 =\cos(2^jt).
\]
Consequently,
\[
 g'(t)=(\cos(2^j t))_{j\geq1}\in c_0.
\]
Thus both $\cos(2^jt)$ and $\cos(2^{j+1}t)$ must tend to zero as $j\to\infty$.
On the other hand, the double-angle formula gives
\[
 \cos(2^j t)\to0
 \quad\Longrightarrow\quad
 \cos(2^{j+1}t)=2\cos^2(2^j t)-1\to-1.
\]
Thus $S\circ g$ is nowhere differentiable on $(0,1)$, contrary to the RNP of $X$. This proves
$\el(X)=\infty$. The last assertion follows since every reflexive space has the RNP.
This completes the proof of Proposition~\ref{prop:RNP}.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}
Lipschitz elasticity need not pass to complemented subspaces. Indeed, by \eqref{eq:c0upper} and
Proposition~\ref{prop:RNP}, respectively,
\[
 \EL(c_0\oplus_\infty\ell_2)\leq2,\quad \el(\ell_2)=\infty.
\]
The projection onto the second summand has norm one.
\end{remark}

\Needspace{9\baselineskip}
\section{Renorming the domain and the range}\label{sec:truncations}

Let $X$ be a separable Banach space with
$\dim(X^{**}/X)=\infty$. Suppose that $R_{\mathrm L}(X)<\infty$.
For $M,B\in\cN(X)$ and bi-Lipschitz bijections $f:X\to X_M$ and
$g:X\to X_B$, we have
\[
 \dist(g\circ f^{-1})\leq\dist(g)\dist(f).
\]
Taking the infima over $f$ and $g$ and using \eqref{eq:radius}, we obtain
\begin{equation}\label{eq:pairdist}
 d_{\mathrm L}(X_M,X_B)\le R_{\mathrm L}(X)^2
                  \quad(M,B\in\cN(X)).
\end{equation}
We shall apply \eqref{eq:pairdist} with a fixed norm $B$ on the range
and a sequence of norms on the domain. We first choose $B$ so that
certain coordinatewise limits can be mapped back into $X$ with
control of the oscillation at a prescribed scale
(Lemma~\ref{lem:cutback}). We then construct an operator $Q:X\to c_0$
and norms $M_m$ on $X$ so that each $a\in c_0$ supported on at most
$m$ coordinates admits approximate liftings $Y_na$ with
$\limsup_{n\to\infty} M_m(Y_na)\le\norm{a}_\infty$
(Lemma~\ref{lem:variationdomain}).

\Needspace{7\baselineskip}
\subsection{Finite-dimensional truncations in the range}

By the Banach--Mazur embedding theorem \cite[Chapter~XI, \S8, Theorem~9]{Banach}, we may identify the separable space $X$ linearly and
isometrically with a closed subspace of $C[0,1]$. Let $\norm{\cdot}$ denote the ambient supremum norm
and fix an integer $L\geq2$. For $r\geq1$, let $P_r f$ be the piecewise linear interpolant given, for
$s=0,\ldots,2^r-1$ and $0\leq\theta\leq1$, by
\[
 P_r f\bigl((s+\theta)2^{-r}\bigr)
 :=(1-\theta)f(s2^{-r})+\theta f((s+1)2^{-r}).
\]
Each value of $P_rf$ is a convex combination of two values of $f$ at points whose distance is $2^{-r}$.
Hence, by the uniform continuity of $f$,
\[
 \norm{P_rf}\leq\norm{f},\quad
 \norm{P_rf-f}\leq
 \sup_{|u-v|\leq2^{-r},\ u,v\in[0,1]}|f(u)-f(v)|\to0.
\]
For $r\leq t$, the function $P_t f$ agrees with $f$ on the coarser mesh, and $P_r f$ is linear on every
finer interval. Hence $P_rP_t=P_tP_r=P_r$. We shall choose a subsequence $(H_j)_{j\geq1}$ of $(P_r)$
and let $H_0:=0$. For any such choice,
\[
 \norm{H_j}\leq1,\quad H_iH_j=H_{\min(i,j)},\quad
 H_j f\to f\quad(f\in C[0,1]).
\]

We need to replace $H_jx$ by a vector of $X$ with the same values on the mesh, since in general $H_jX$
need not be contained in $X$. In the following lemma we require, in addition, that all the replacements
for a given mesh belong to a fixed finite-dimensional subspace of $X$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:cut-correction}
Let $H=0$ or $H=P_r$ for some $r\geq1$. For $v\in HX$, we define
\[
 \gamma(v):=\inf\{\norm{u-v}:u\in X,\ Hu=v\}.
\]
Then $\gamma$ is a continuous seminorm on $HX$, and there is a map $J:HX\to X$ whose range spans a
finite-dimensional space and which satisfies
\begin{equation}\label{eq:exactcut}
 HJ(v)=v,\quad \norm{J(v)-v}\leq2\gamma(v)
 \quad(v\in HX).
\end{equation}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Let $v,w\in HX$ and choose $x,y\in X$ such that $Hx=v$ and $Hy=w$. Since $H(x+y)=v+w$, we have
\[
 \gamma(v+w)\leq\norm{(x+y)-(v+w)}
 \leq\norm{x-v}+\norm{y-w}.
\]
Taking the infimum over $x$ and $y$ separately gives $\gamma(v+w)\leq\gamma(v)+\gamma(w)$.
For $\alpha\ne0$, multiplication by $\alpha$ maps the lifts of $v$ onto the lifts of $\alpha v$.
Hence
\[
 \gamma(\alpha v)=\inf_{x\in X,\,Hx=v}\norm{\alpha x-\alpha v}=|\alpha|\gamma(v),
\]
and $\gamma(0)=0$ by taking the zero lift. Thus $\gamma$ is a seminorm on the finite-dimensional
space $HX$ and is continuous. If $\gamma(v)=0$, a sequence of lifts in $X$ converges to $v$,
so $v\in X$ since $X$ is closed. Conversely, $Hv=v$ for every $v\in HX$, so each $v\in HX\cap X$
is its own lift. It follows that $\ker\gamma=HX\cap X$. Put
\[
 F:=HX/(HX\cap X),\quad \norm{[v]}_F:=\gamma(v).
\]
If $F=\{0\}$, then $HX\subseteq X$, so $J(v)=v$ satisfies \eqref{eq:exactcut}.
Assume that $F\ne\{0\}$. Since $F$ is finite dimensional, its unit
sphere is compact. We can therefore choose a finite $1/4$-net
$\mathcal A$ in the unit sphere of $F$. For each $\sigma\in\mathcal A$, choose $v_\sigma\in HX$
representing $\sigma$. Since $\gamma(v_\sigma)=1$, we can choose $x_\sigma\in X$ with
\[
 Hx_\sigma=v_\sigma,\quad
 c_\sigma:=x_\sigma-v_\sigma\in\ker H,\quad
 \norm{c_\sigma}\leq\frac{3}{2}.
\]
For $v\in HX$, we expand $[v]$ in terms of the net points so that we can
use the same finite family of corrections $(c_\sigma)_{\sigma\in\mathcal A}$
for every $v$. Put $u_0:=[v]$. Given $u_{r-1}$, let $a_r:=\norm{u_{r-1}}_F$.
If $a_r>0$, choose
$\sigma_r\in\mathcal A$ with $\norm{u_{r-1}/a_r-\sigma_r}_F\leq1/4$. If $a_r=0$, choose any
$\sigma_r\in\mathcal A$. In either case,
\[
 u_r:=u_{r-1}-a_r\sigma_r,\quad
 \norm{u_r}_F\le\frac{1}{4}\norm{u_{r-1}}_F\le4^{-r}\gamma(v).
\]
For every $s\geq1$ the recursion gives
\[
 [v]-\sum_{r=1}^s a_r\sigma_r=u_s,\qquad
 \sum_{r=1}^s |a_r|=\sum_{r=1}^s\norm{u_{r-1}}_F
 \leq\gamma(v)\sum_{r=1}^s4^{1-r}.
\]
Since $\norm{u_s}_F\leq4^{-s}\gamma(v)\to0$, letting $s\to\infty$ gives
\[
 [v]=\sum_{r\geq1}a_r\sigma_r,\quad
 \sum_{r\geq1}|a_r|\leq \frac{4}{3}\gamma(v).
\]
Fix one such expansion for each $v\in HX$ and define
\[
 J(v):=v+\sum_r a_rc_{\sigma_r}
     =\Big(v-\sum_r a_rv_{\sigma_r}\Big)+\sum_r a_rx_{\sigma_r}.
\]
All three series converge absolutely since $\mathcal A$ is finite. Indeed, the coefficients are
summable and both families $(v_\sigma)$ and $(x_\sigma)$ are bounded. By the identity in $F$,
\[
 \Big[v-\sum_r a_r v_{\sigma_r}\Big]=[v]-\sum_r a_r\sigma_r=0.
\]
Hence $v-\sum_r a_rv_{\sigma_r}\in HX\cap X$. Also $\sum_r a_rx_{\sigma_r}$
belongs to $X$ since each $x_{\sigma_r}\in X$ and $X$ is closed. In particular,
\[
 J(HX)\subseteq X\cap\bigl(HX+\operatorname{span}
                              \{c_\sigma:\sigma\in\mathcal A\}\bigr).
\]
The space on the right is finite dimensional. Finally, since $H$ is
bounded and the series defining $J(v)$ converges absolutely, we may
apply $H$ term by term. Using $Hc_\sigma=0$ for every $\sigma\in\mathcal A$,
we obtain
\postdisplaypenalty=10000
\begin{align*}
 HJ(v)&=Hv+\sum_r a_rHc_{\sigma_r}=Hv=v,\\
 \norm{J(v)-v}&\leq\sum_r|a_r|\norm{c_{\sigma_r}}
       \leq\frac{3}{2}\sum_r|a_r|\leq2\gamma(v),
\end{align*}
which proves \eqref{eq:exactcut}.
This completes the proof of Lemma~\ref{lem:cut-correction}.
\end{proof}

We now choose the subsequence $(H_j)$. Starting with $H_0=0$, we apply Lemma~\ref{lem:cut-correction}
at stage $j$ with $H=H_j$. Let $\gamma_j$ and $J_j$ denote the resulting seminorm and map. Thus
$\gamma_0(0)=0$ and $J_0(0)=0$. Once $H_j$ and $J_j$ have been chosen, take $H_{j+1}$ on a finer mesh
so that
\begin{equation}\label{eq:cutmesh}
 \norm{(I-H_{j+1})J_j(v)}\leq L^{-2}
       \quad(v\in H_jX,\ \norm{v}\leq1).
\end{equation}
Indeed, by \eqref{eq:exactcut} and the continuity of $\gamma_j$,
\[
 \sup_{v\in H_jX,\ \norm{v}\leq1}\norm{J_j(v)}
 \leq 1+2\sup_{v\in H_jX,\ \norm{v}\leq1}\gamma_j(v)<\infty.
\]
Since $J_j(H_jX)$ spans a finite-dimensional space, the image of the unit ball has compact closure.
This conclusion uses only boundedness of the image of the ball and does not require continuity of
$J_j$. Choose a finite $1/(4L^2)$-net in that closure and take $H_{j+1}=P_r$ on a finer mesh with
$\norm{(I-P_r)u}\leq1/(2L^2)$ at every net point $u$. For $w=J_j(v)$, $\norm{v}\leq1$, and a nearest
net point $u$,
\[
 \norm{(I-P_r)w}\leq2\norm{w-u}+\norm{(I-P_r)u}\leq L^{-2},
\]
which proves \eqref{eq:cutmesh}.

To pass to coordinatewise limits we work with sequences
\[
 z=(z_j)_{j\geq0},\quad z_j\in H_jX,\quad H_i z_j=z_i
 \quad(0\leq i\leq j).
\]
In particular, $z_0=0$. For $n\geq0$, define
\begin{align*}
 V_{L,n}(z):=&\sup\left\{\sum_{i=1}^r\norm{z_{b_i}-z_{a_i}}:
   1\leq r\leq L,\ n\leq a_1<b_1\leq\cdots\leq a_r<b_r\right\},\\
 B_n(z):=&\max\left\{V_{L,n}(z),\,L\sup_{j>n}\gamma_j(z_j)\right\}.
\end{align*}
Let $V_L:=V_{L,0}$ and $B:=B_0$, and let
\[
 Z:=\{z=(z_j)_{j\geq0}: z_j\in H_jX,\ H_iz_j=z_i\ (i\leq j),\quad
 B(z)<\infty\}.
\]
Both terms in the maximum defining $B$ are seminorms on $Z$. Taking a single interval $(0,j]$ shows
that $\sup_j\norm{z_j}\leq V_L(z)$, so $B$ is a norm on $Z$. For $x\in X$ we identify $x$ with $(H_j
x)_j$. This identification is one-to-one since $H_jx\to x$. If $n\leq a<b$, then
\[
 \norm{H_bx-H_ax}\leq\norm{x-H_bx}+\norm{x-H_ax}
 \leq2\sup_{j\geq n}\norm{x-H_jx}.
\]
Summing over at most $L$ intervals and using $x$ as a lift of $H_jx$, we obtain
\begin{align*}
 V_{L,n}(x)\leq&2L\sup_{j\geq n}\norm{x-H_jx},\\
 \sup_{j>n}\gamma_j(H_jx)\leq&\sup_{j>n}\norm{x-H_jx}.
\end{align*}
For $n=0$, each increment also satisfies $\norm{H_bx-H_ax}\le2\norm{x}$. Since $\sup_j\norm{H_jx}=\norm{x}$, we obtain
\begin{equation}\label{eq:targetB}
 \norm{x}\leq B(x)\leq2L\norm{x},\quad B_n(x)\to0.
\end{equation}
For $f\in C[0,1]$, we define $V_L(f)$ by substituting $z_j=H_jf$ and $n=0$
in the formula for $V_{L,n}(z)$. This makes sense even when $f\notin X$.

Since $\norm{z_j}\leq B(z)$ and $\dim H_jX<\infty$, a diagonal argument yields a subsequence of any
$B$-bounded sequence in $Z$ which converges in norm in each coordinate. If $z^{(r)}_j\to z_j$ for each
$j$ and $\sup_r B(z^{(r)})<\infty$, then
\begin{equation}\label{eq:target-lsc}
 z=(z_j)_j\in Z,\quad
 B(z)\leq\liminf_{r\to\infty} B(z^{(r)}).
\end{equation}
Indeed, the relations $H_i z^{(r)}_j=z^{(r)}_i$ pass to the limit. Put $C=\liminf_r B(z^{(r)})$. For
any fixed family of intervals admissible for $V_L$ and any fixed $j\geq1$, we have
\begin{align*}
 \sum_{i=1}^p\norm{z_{b_i}-z_{a_i}}
 &=\lim_{r\to\infty}\sum_{i=1}^p
     \norm{z^{(r)}_{b_i}-z^{(r)}_{a_i}}\leq C,\\
 L\gamma_j(z_j)&=\lim_{r\to\infty}L\gamma_j(z_j^{(r)})\leq C,
\end{align*}
where the second equality follows from the continuity of $\gamma_j$. Taking the two suprema, we obtain
$B(z)\leq C$, as required.

We shall apply the next lemma to the coordinatewise limits in \eqref{eq:target-lsc}.
The first estimate compares $Rz$ with every $y\in X$ such that $B(z-y)\leq\delta$.
The second controls the oscillation of $R$ on pairs at $B$-distance at most $\delta/L$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:cutback}
For $0<\delta<1$, let
\[
 \mathcal D:=\{z\in Z:B(z)\leq1,\ B(z-y)\leq\delta
                                      \text{ for some }y\in X\}.
\]
There is a map $R:\mathcal D\to X$ that fixes zero and satisfies
\begin{align}
 B(Rz-y)\leq&4\delta+\frac{4}{L}
    &&(z\in\mathcal D,\ y\in X,\ B(z-y)\leq\delta),
                         \label{eq:cutanchor}\\
 B(Rz-Rw)\leq& B(z-w)+\frac{10}{L}
    &&(z,w\in\mathcal D,\ B(z-w)\leq\frac{\delta}{L}).
                         \label{eq:cutclose}
\end{align}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
\textbf{Step}~\textit{1.} For $z\in\mathcal D$ we choose $L$ truncations of $z$ at equally
spaced levels of the tail seminorms. The map $R$ is defined by averaging these truncations
after applying the corrections $J_n$. Recall that $B_n$ decreases with $n$ and that
\[
 |B_n(z)-B_n(w)|\leq B_n(z-w)\leq B(z-w).
\]
Choose $y\in X$ with $B(z-y)\leq\delta$. Then $B_n(z)\leq B_n(z-y)+B_n(y)\leq\delta+B_n(y)$.
As $y\in X$, it follows that, for $1\leq i\leq L$,
\[
 \lim_n B_n(z)\leq\delta+\lim_n B_n(y)
 \byeq{eq:targetB}{=}\delta<2\delta\leq(3-\frac{i}{L})\delta.
\]
For $1\leq i\leq L$, define
\[
 n_i(z):=\min\{n\geq0:B_n(z)\leq(3-\frac{i}{L})\delta\},\quad
 Rz:=\frac{1}{L}\sum_{i=1}^L J_{n_i(z)}(z_{n_i(z)}).
\]
Since $\lim_n B_n(z)\leq\delta$ and each threshold is at least $2\delta$,
every minimum exists. As the thresholds decrease with $i$, we have
$n_1(z)\leq\cdots\leq n_L(z)$. We used $y$ only to prove existence of the minima.
Thus the indices $n_i(z)$ and $Rz$ are independent of $y$.
Since $J_0(0)=0$ and $n_i(0)=0$, we have $R0=0$.

We next estimate the error incurred in replacing $z_n\in H_nX$ by the vector
$J_n(z_n)\in X$. For $n\geq0$, put
\[
 c_n:=J_n(z_n)-z_n.
\]
Since $B(z)\leq1$, we have $\norm{z_n}\leq1$ and $\gamma_n(z_n)\leq1/L$, also for $n=0$ since $z_0=0$.
Since $H_nz_n=H_{n+1}z_n=z_n$, the two estimates for $J_n$ give
\begin{align*}
 H_nc_n&=H_nJ_n(z_n)-z_n\byeq{eq:exactcut}{=}0,\\
 \norm{c_n}&=\norm{J_n(z_n)-z_n}
   \byeq{eq:exactcut}{\leq}2\gamma_n(z_n)\leq\frac{2}{L},\\
 \norm{(I-H_{n+1})c_n}
 &=\norm{(I-H_{n+1})J_n(z_n)}\byeq{eq:cutmesh}{\leq} L^{-2}.
\end{align*}
In any family of intervals in the definition of $V_L(c_n)$, intervals $(a,b]$ with $b\leq n$ contribute
nothing. Indeed, $H_jc_n=H_jH_nc_n=0$ for $j\leq n$. At most one interval satisfies $a\leq n<b$, and
for this interval
\[
 \norm{(H_b-H_a)c_n}=\norm{H_bc_n}\leq\norm{c_n}\leq2/L.
\] For $a>n$, we have
\[
 \norm{(H_b-H_a)c_n}
 =\norm{(H_b-H_a)(I-H_{n+1})c_n}\leq\frac{2}{L^2}.
\]
The sum is therefore at most $2/L+2L/L^2=4/L$. For $j>n$, take $J_n(z_n)\in X$
as a lift of $H_jJ_n(z_n)$. This gives
\begin{equation}\label{eq:cuterrors}
 V_L(c_n)\leq\frac{4}{L},\quad
 \gamma_j(H_j J_n(z_n))\leq\norm{(I-H_j)J_n(z_n)}\leq\frac{2}{L^2}
 \ (j>n).
\end{equation}
Indeed, for $j>n$,
\[
 \norm{(I-H_j)J_n(z_n)}
 =\norm{(I-H_j)(I-H_{n+1})J_n(z_n)}
 \byeq{eq:cutmesh}{\leq}\norm{I-H_j}L^{-2}\leq2L^{-2}.
\]

\medskip\noindent\textbf{Step}~\textit{2.} Fix any $y\in X$ with $B(z-y)\leq\delta$.
To prove \eqref{eq:cutanchor}, first compare $y$ with a single summand $J_n(z_n)$
of the average. Fix $i$ and put $n=n_i(z)$, so $B_n(z)\leq(3-i/L)\delta\leq3\delta$.
Since $H_jz_n=z_{\min(j,n)}$, we have
\[
 (z_b-H_bz_n)-(z_a-H_az_n)
 =z_{\max(b,n)}-z_{\max(a,n)}.
\]
Hence the increment of $(z_j-H_jz_n)_j$ on $(a,b]$ equals the increment of $z$ on
$(a,b]\cap(n,\infty)$, with the convention that an empty intersection contributes zero.
For any family of intervals admissible for $V_L$, there are at most $L$ nonempty
intersections. These are pairwise disjoint and form an admissible family for $V_{L,n}$.
Writing
\[
 H_j(z_n-y)=(z_j-H_jy)-(z_j-H_jz_n),
\]
and applying the triangle inequality to each increment, we obtain
\[
 V_L(z_n-y)\leq V_L(z-y)+V_{L,n}(z)
 \leq\delta+B_n(z)\leq4\delta.
\]
For $1\leq j\leq n$, we have $H_jJ_n(z_n)=z_j$, so
\[
 L\gamma_j(H_j(J_n(z_n)-y))=L\gamma_j(z_j-H_jy)\leq\delta.
\]
For $j>n$,
\[
 L\gamma_j(H_jy)\leq B_n(y)\leq B_n(z)+B(z-y)\leq4\delta.
\]
Combining these bounds with the estimates for $c_n$ and $J_n(z_n)$ in Step~1 gives
\begin{align*}
 V_L(J_n(z_n)-y)&\leq V_L(z_n-y)+V_L(c_n)
  \byeq{eq:cuterrors}{\leq}4\delta+\frac{4}{L},\\
 L\gamma_j(H_j(J_n(z_n)-y))
 &\leq L\gamma_j(H_jJ_n(z_n))+L\gamma_j(H_jy)\\
 &\byeq{eq:cuterrors}{\leq}\frac{2}{L}+4\delta\qquad(j>n).
\end{align*}
Taking the maximum, we find that
\[
 B(J_n(z_n)-y)\leq
 \max\{4\delta+\frac{4}{L},\,\delta,\,4\delta+\frac{2}{L}\}=4\delta+\frac{4}{L}.
\]
The bound is independent of $i$. Averaging over $i$ and using the triangle inequality for $B$ gives
\[
 B(Rz-y)\leq\frac{1}{L}\sum_{i=1}^L B(J_{n_i(z)}(z_{n_i(z)})-y)
          \leq4\delta+\frac{4}{L},
\]
which proves \eqref{eq:cutanchor}.

\medskip\noindent\textbf{Step}~\textit{3.} Let $z,w\in\mathcal D$ be as in \eqref{eq:cutclose}.
The truncation indices of $z$ and $w$ may differ. To compare the two averages, put
\[
 d:=B(z-w)\leq\frac{\delta}{L},\quad p_i:=n_i(z),\quad q_i:=n_i(w).
\]
Since consecutive thresholds differ by $\delta/L$,
\begin{equation}\label{eq:cutorder}
 p_i\leq q_{i+1},\quad q_i\leq p_{i+1}\quad(1\leq i<L).
\end{equation}
Indeed, by the definition of $q_{i+1}$,
\[
 B_{q_{i+1}}(z)\leq B_{q_{i+1}}(w)+d
 \leq (3-\frac{i+1}{L})\delta+\frac{\delta}{L}=(3-\frac{i}{L})\delta.
\]
By the minimality of $p_i$, we have $p_i\leq q_{i+1}$. Interchanging $z$ and $w$
gives $q_i\leq p_{i+1}$. Both sequences of indices are nondecreasing, so by
\eqref{eq:cutorder},
\[
 \max\{p_i,q_i\}\leq\min\{p_{i+1},q_{i+1}\}\quad(1\leq i<L).
\]
Thus the intervals $I_i=(\min\{p_i,q_i\},\max\{p_i,q_i\}]$ are pairwise disjoint.

To estimate the variation, write
\[
 z_{p_i}-w_{q_i}=(z_{p_i}-w_{p_i})+(w_{p_i}-w_{q_i}).
\]
For the first term, we have
\[
 H_j(z_{p_i}-w_{p_i})=(z-w)_{\min(j,p_i)}.
\]
Consequently, intersecting the intervals in the definition of $V_L$ with $(0,p_i]$, we obtain
\[
 V_L(z_{p_i}-w_{p_i})\leq V_L(z-w)\leq d.
\] For the terms arising from the change of truncation index, we estimate the
variation of their sum before taking the average. We claim that
\[
 V_L\left(\sum_{i=1}^L(w_{p_i}-w_{q_i})\right)\leq2V_L(w)\leq2.
\]
Indeed, take a family of at most $L$ disjoint intervals admissible for $V_L$. For each interval $(a,b]$
in this family, we deduce from $H_jw_n=w_{\min\{j,n\}}$ that
\[
 (H_b-H_a)(w_{p_i}-w_{q_i})=
 \begin{cases}
  \sgn(p_i-q_i)(w_v-w_u), & (a,b]\cap I_i=(u,v]\ne\varnothing,\\
  0, & (a,b]\cap I_i=\varnothing.
 \end{cases}
\]
Let $\mathcal I$ be the family of intervals chosen for $V_L$ and let $\mathcal J$ consist of the
nonempty $I_i$. Both families consist of pairwise disjoint intervals. If $K=(a,b]\in\mathcal I$ and
$I=(u,v]\in\mathcal J$ intersect, their intersection has left endpoint $\max\{a,u\}$. Distinct nonempty
intersections are disjoint and hence have distinct left endpoints. It follows that
\[
 \big|\{(K,I)\in\mathcal I\times\mathcal J:K\cap I\ne\varnothing\}\big|
 \leq|\mathcal I|+|\mathcal J|\leq2L.
\] Split the nonempty intersections into two families of at most $L$ intervals
each. In each family the sum of the norms of the increments of $w$ is at most
$V_L(w)$. The triangle inequality now gives the claimed bound $2V_L(w)$.
Writing $c_n(z)$ and $c_n(w)$ for the respective corrections in Step~1, we have
\begin{align*}
 L(Rz-Rw) =&\sum_{i=1}^L (z_{p_i}-w_{p_i})+\sum_{i=1}^L(w_{p_i}-w_{q_i})\\
 &\quad+\sum_{i=1}^L(c_{p_i}(z)-c_{q_i}(w)).
\end{align*}
For the last sum, the triangle inequality and Step~1 give
\[
 V_L\Big(\sum_{i=1}^L(c_{p_i}(z)-c_{q_i}(w))\Big)
 \leq\sum_{i=1}^L\big(V_L(c_{p_i}(z))+V_L(c_{q_i}(w))\big)
 \byeq{eq:cuterrors}{\leq}2L\frac{4}{L}=8.
\]
Adding the bounds for the three sums and dividing by $L$, we get
\[
 V_L(Rz-Rw)\leq \frac{Ld+2+8}{L}=d+\frac{10}{L}.
\]

To complete the estimate of $B(Rz-Rw)$, it remains to bound
$L\gamma_j(H_j(Rz-Rw))$ uniformly in $j$. For $j\geq1$, let
\[
 \alpha_j(z):=L^{-1}|\{i:p_i\geq j\}|,\quad
 \alpha_j(w):=L^{-1}|\{i:q_i\geq j\}|.
\]
For fixed $j$, the indicators of the conditions $p_i\geq j$ and $q_i\geq j$ differ precisely when $j\in
I_i$. Since the intervals $I_i$ are disjoint, at most one summand changes. Thus
\[
 |\alpha_j(z)-\alpha_j(w)|
 \leq\frac{1}{L}\sum_{i=1}^L\ind_{I_i}(j)\leq\frac{1}{L}.
\]
If $p_i\geq j$, then
$H_jJ_{p_i}(z_{p_i})=H_jH_{p_i}J_{p_i}(z_{p_i})=H_j z_{p_i}=z_j$
by \eqref{eq:exactcut}. Separating these terms from those with $p_i<j$, we have
\begin{align*}
 H_jRz&=\alpha_j(z)z_j+e_j(z),\qquad
 e_j(z):=\frac{1}{L}\sum_{p_i<j}H_jJ_{p_i}(z_{p_i}),\\
 \gamma_j(e_j(z))&\leq\frac{1}{L}\sum_{p_i<j}\gamma_j(H_jJ_{p_i}(z_{p_i}))
 \byeq{eq:cuterrors}{\leq}\frac{1}{L}\sum_{p_i<j}\frac{2}{L^2}
                      \leq\frac{2}{L^2}.
\end{align*}
Likewise, $H_jRw=\alpha_j(w)w_j+e_j(w)$ with $\gamma_j(e_j(w))\leq2/L^2$.
Since $\alpha_j(z)\leq1$, $L\gamma_j(w_j)\leq1$ and
$L\gamma_j(z_j-w_j)\leq B(z-w)=d$, we use
\begin{align*}
 H_j(Rz-Rw) =&\alpha_j(z)(z_j-w_j)+(\alpha_j(z)-\alpha_j(w))w_j\\
 &\quad+e_j(z)-e_j(w)
\end{align*}
to obtain
\[
 L\gamma_j(H_j(Rz-Rw))
 \leq L \gamma_j(z_j-w_j)+L|\alpha_j(z)-\alpha_j(w)|\gamma_j(w_j)+\frac{4}{L}
 \leq d+\frac{5}{L}.
\]
Taking the supremum over $j$ and using the variation bound, we obtain
\[
 B(Rz-Rw)\leq\max\{d+\frac{10}{L},d+\frac{5}{L}\}=B(z-w)+\frac{10}{L}.
\]
This completes the proof of Lemma~\ref{lem:cutback}.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}
Kalton \cite[Theorems~5.1 and~5.2(i)]{K12} used estimates on the
tails of series to construct a Lipschitz retraction of $Y^{**}$ onto
$Y$ for every separable Banach space $Y$ with an unconditional
finite-dimensional decomposition. Here the projections act on
$C[0,1]$. The correction in \eqref{eq:exactcut} of
Lemma~\ref{lem:cut-correction} brings each truncation back into $X$, and the variation term in $B$
controls the effect of changing the truncation indices in \eqref{eq:cutclose}.
\end{remark}

\Needspace{7\baselineskip}
\subsection{Liftings of sparse vectors}

For $m\geq1$, we define
\[
 \Sigma_m:=\{a\in c_{00}:|\supp a|\leq m\}.
\]
We now construct the norms on the domain. To explain the choice
of the variation in \eqref{eq:sourcevariation}, fix $a\in\Sigma_m$.
For the approximate liftings $Y_na$ below, the sequence $(A_lY_na)_l$
will be uniformly close to the step sequence $(\ind_{\{l>n\}}a)_l$
as $n\to\infty$. Thus only one increment can contribute appreciably
to the variation.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:variationdomain}
Suppose that $X$ is separable and $\dim(X^{**}/X)=\infty$. Then there exist a bounded linear operator
$Q:X\to c_0$, an increasing sequence of positive integers $b_j$, and uniformly bounded operators
$A_j:X\to\operatorname{span}\{e_i:1\leq i\leq b_j\}$ such that $A_jx\to Qx$ for every $x\in X$. Let
$A_0:=0$ and $A_\infty:=Q$, and define
\begin{equation}\label{eq:sourcevariation}
 W_m(x):=\sup_{\substack{1\leq r\leq m\\
                  0=j_0<j_1<\cdots<j_r\leq\infty}}
 \sum_{\nu=1}^r\norm{(A_{j_\nu}-A_{j_{\nu-1}})x}_\infty.
\end{equation}
For each $m\geq1$, the formula
\[
 M_m(x):=\max\{\frac{\norm{x}}{5m},W_m(x)\}
\]
defines an equivalent norm on $X$. Moreover, there is a sequence of linear maps $Y_n:c_{00}\to X$ such
that for every $m\geq1$ and every $a\in\Sigma_m$,
\begin{equation}\label{eq:sparselift}
 QY_na\to a,\quad
 \limsup_{n\to\infty} M_m(Y_na)\leq\norm{a}_\infty.
\end{equation}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
We construct a bounded sequence $(u_i)$ in $X^{**}$, a bounded operator
$Q:X\to c_0$ and finite-rank operators $Q_j:X\to c_0$ such that
\[
 Q_jx\to Qx\quad(x\in X),\qquad Q^{**}u_i=e_i,\qquad Q_j^{**}u_i=0
 \quad(i,j\geq1).
\]
In Step~3 we use the two bidual identities to choose, for each $i$, a vector
$y\in X$ with $Qy$ close to $e_i$ and $Q_jy$ close to zero for finitely many
prescribed $j$. Once $y$ is fixed, $Q_jy\to Qy$ allows us to bound
$\norm{Q_jy-e_i}_\infty$ by $\norm{Qy-e_i}_\infty$ plus an arbitrarily small
error for all sufficiently large $j$.

\medskip\noindent\textbf{Step}~\textit{1.} We prove the following form of
Helly's theorem for use with both $X$ and $X^*$ (cf.\ \cite[Exercise~3.84]{FHHMZ}). We require exact interpolation on a
finite-dimensional subspace of the dual and only an upper bound
for the norm of the interpolating vector.
Let $E$ be a Banach space and $F$ a finite-dimensional subspace of $E^*$. Put
\[
 F_\perp:=\{x\in E:f(x)=0\text{ for all }f\in F\},\quad
 J:E/F_\perp\to F^*,\quad J[x](f):=f(x).
\]
The map $J$ is injective. If its range were proper, a nonzero $f\in F=F^{**}$ would vanish on that
range, so $f(x)=0$ for every $x\in E$. Thus $J$ is onto. Suppose that $g\in E^*$ vanishes on $F_\perp$.
Then $J[x]\mapsto g(x)$ defines a linear functional on $F^*$. Since $F$ is finite dimensional, there is
an $f\in F$ such that
\[
 g(x)=(J[x])(f)=f(x)\qquad(x\in E).
\]
Consequently, $(F_\perp)^\perp=F$. Let $q:E\to E/F_\perp$ be the
quotient map. For each $f\in F$, the functional $\widetilde f$ given by
$\widetilde f([x])=f(x)$ is well defined. Taking the infimum in
$|f(x)|=|f(x+z)|\leq\norm{f}\norm{x+z}$ over $z\in F_\perp$ gives
$\norm{\widetilde f}\leq\norm{f}$. Conversely, $f=\widetilde f\circ q$
and $\norm q\leq1$, so $\norm{f}\leq\norm{\widetilde f}$.
Every functional on the quotient arises in this way, since its
composition with $q$ vanishes on $F_\perp$. Thus $q^*$ maps
$(E/F_\perp)^*$ isometrically onto $F$. Applying the Hahn--Banach
theorem in its norming form \cite[Theorem~2.2 and Corollary~2.3]{FHHMZ}
to the nonzero elements of $E/F_\perp$, and observing that both
sides vanish for $[x]=0$, we obtain
\[
 \norm{[x]}=\sup_{f\in F,\ \norm{f}\leq1}|f(x)|=\norm{J[x]}.
\]
Thus $J$ is an isometry onto $F^*$. For $\phi\in F^*$, the infimum of $\norm{x}$ over
the representatives of $J^{-1}\phi$ is $\norm{\phi}$. Given $\eta>0$, choose such an $x$ with
\begin{equation}\label{eq:finite-restriction}
 f(x)=\phi(f)\quad(f\in F),\quad \norm{x}\leq\norm{\phi}+\eta.
\end{equation}

\medskip\noindent\textbf{Step}~\textit{2.} We choose representatives in
$X^{**}$ of a basic sequence in $X^{**}/X$. We shall use
\eqref{eq:finite-restriction} with $E=X$ to adjust these representatives
by elements of $X$ and with $E=X^*$ to construct functionals taking
prescribed values on the adjusted representatives.

Identify $X$ with its canonical image in $X^{**}$, so that $x(f)=f(x)$ for $x\in X$,
$f\in X^*$. Let $\pi:X^{**}\to X^{**}/X$ be the quotient map. Since
$X$ is closed in $X^{**}$ and $X^{**}/X$ is infinite dimensional,
Mazur's theorem \cite[Theorem~4.19]{FHHMZ} gives a basic sequence in
$X^{**}/X$. Dividing each term by its norm gives a normalized basic
sequence $(\xi_i)$ with the same partial sum projections. On the
closed linear span $G=\spancl\{\xi_i:i\geq1\}$, let $\xi_i^*$ denote the coordinate functionals and
$S_j$ the partial sum projections. Thus
\[
 \norm{\xi_i}=1,\quad \xi_i^*(\xi_k)=\delta_{ik},\quad
 S_0:=0,\quad S_j u:=\sum_{i=1}^j \xi_i^*(u)\xi_i\to u
 \quad(u\in G).
\]
For each $u\in G$, the sequence $(S_j u)_j$ converges to $u$ and is
therefore bounded. Since $G$ is a Banach space, the
uniform boundedness principle gives $K:=2\sup_j\norm{S_j}<\infty$. In particular,
\[
 |\xi_i^*(u)|=\norm{(S_i-S_{i-1})u}\leq K\norm{u}
 \quad(u\in G).
\]
Fix a dense sequence $(d_i)$ in $X$. We construct uniformly bounded representatives $u_i\in X^{**}$ of
$\xi_i$ and a uniformly bounded array $(f_{ij})_{1\leq i\leq j}$ in $X^*$ with
\begin{equation}\label{eq:dualtable}
 u_k(f_{ij})=\delta_{ik}\quad(k\geq1),\quad
 f_{ij}(d_l)=0\quad(l\leq j).
\end{equation}
At stage $j$, we have $\inf\{\norm{v}:\pi v=\xi_j\}=\norm{\xi_j}=1$
by the definition of the quotient norm. We may therefore choose
$v_j\in X^{**}$ with $\pi v_j=\xi_j$ and $\norm{v_j}\leq2$. Apply
\eqref{eq:finite-restriction} with
\[
 E=X,\quad F=\operatorname{span}\{f_{il}:1\leq i\leq l<j\},
 \quad\phi=v_j|_F,\quad\eta=1.
\]
For $j=1$ we take $F=\{0\}$. The resulting $x_j\in X$ satisfies
\[
 f(x_j)=v_j(f)\quad(f\in F),\qquad
 \norm{x_j}\byeq{eq:finite-restriction}{\leq}\norm{v_j|_F}+1\leq3.
\]
Consequently, for $u_j:=v_j-x_j$,
\[
 \pi u_j=\pi v_j=\xi_j,\quad u_j|_F=0,\quad
 \norm{u_j}\leq\norm{v_j}+\norm{x_j}\leq5.
\]
Thus $u_j$ annihilates all the functionals chosen at earlier stages. To construct
the new functionals $f_{ij}$, $i\leq j$, apply \eqref{eq:finite-restriction} with
\begin{align*}
 E=&X^*,\quad F=\operatorname{span}\{u_1,\ldots,u_j,d_1,\ldots,d_j\}
 \subseteq X^{**},\\
 \phi=&\xi_i^*\circ(\pi|_F),\quad \eta=1.
\end{align*}
Since $\pi F\subseteq G$ and $\norm\pi\leq1$, we have $\norm\phi\leq K$. The resulting $f_{ij}\in X^*$ satisfies
\[
 \norm{f_{ij}}\leq K+1,\quad
 u_k(f_{ij})=\xi_i^*(\xi_k)=\delta_{ik},\quad
 f_{ij}(d_k)=\xi_i^*(0)=0
 \quad(k\leq j).
\]
For $k>j$, the representative $u_k$ chosen at stage $k$ annihilates $f_{ij}$, so
$u_k(f_{ij})=0=\delta_{ik}$. This proves \eqref{eq:dualtable}.

We now construct the operators. For each $x\in X$, by \eqref{eq:dualtable} and the density of $(d_l)$,
\[
 \max_{i\leq j}|f_{ij}(x)|
 \leq (K+1)\min_{l\leq j}\norm{x-d_l}\to0.
\]
In particular, $f_{ii}(x)\to0$, since $|f_{ii}(x)|\leq\max_{l\leq i}|f_{li}(x)|$. Thus the following
operators take their values in $c_0$. Put
\[
 Qx:=(f_{ii}(x))_{i\geq1}\in c_0,\quad
 Q_jx:=\sum_{i=1}^j(f_{ii}(x)-f_{ij}(x))e_i.
\]
Then $\norm{Q}\leq K+1$, $\sup_j\norm{Q_j}\leq2(K+1)$, and
\[
 \norm{Q_jx-Qx}_\infty
 =\max\left\{\max_{i\leq j}|f_{ij}(x)|,\sup_{i>j}|f_{ii}(x)|\right\}
 \to0.
\]
Under the identification $c_0^{**}=\ell_\infty$, evaluation at the $s$th coordinate gives
\begin{align*}
 (Q_j^{**}u_i)_s &=u_i(Q_j^*e_s^*)=
 \begin{cases}
  u_i(f_{ss})-u_i(f_{sj})\byeq{eq:dualtable}{=}\delta_{si}-\delta_{si}=0,&s\leq j,\\
 0,&s>j,
 \end{cases}\\
 (Q^{**}u_i)_s&=u_i(f_{ss})\byeq{eq:dualtable}{=}\delta_{si},
\end{align*}
where $e_s^*(x)=x_s$ for $x\in c_0$. Thus
\begin{equation}\label{eq:sparse-bidual}
 Q_j^{**}u_i=0,\quad Q^{**}u_i=e_i\quad(i,j\geq1).
\end{equation}

\medskip\noindent\textbf{Step}~\textit{3.} We pass from \eqref{eq:sparse-bidual}
to estimates in $X$ for a finite set of operators. We shall choose $(b_l)$
inductively and take $A_l=Q_{b_l}$. Put $b_1:=1$. Suppose that $b_1<\cdots<b_n$
have been chosen. For $1\leq i\leq n$ we claim that there is a $y_{i,n}\in X$ satisfying
\begin{equation}\label{eq:earlytimes}
 \norm{y_{i,n}}\leq5,\quad
 \max_{l\leq n}\norm{Q_{b_l}y_{i,n}}_\infty\leq\frac{1}{n},\quad
 \norm{Qy_{i,n}-e_i}_\infty\leq\frac{1}{n}.
\end{equation}
To justify this choice, let
\[
 V:=\Big(\bigoplus_{l=1}^{n+1} c_0\Big)_{\ell_\infty},\quad
 T:X\to V,\quad Tx:=(Q_{b_1}x,\ldots,Q_{b_n}x,Qx).
\]
For $i\leq n$, we have $\norm{u_i}\leq5$, so $u_i/5\in B_{X^{**}}$.
By Goldstine's theorem \cite[Theorem~3.96]{FHHMZ}, $u_i/5$ belongs
to the weak-star closure of $B_X$ in $X^{**}$. Multiplying by $5$, we
obtain $u_i\in\overline{5B_X}^{\,w^*}$. Since $(T^{**}u)(v^*)=u(T^*v^*)$ for $v^*\in V^*$, the map $T^{**}$ is
weak-star continuous. Under the canonical identifications, $T^{**}x=Tx$ for $x\in X$.
In particular, $T^{**}u_i$ lies in the weak-star closure of $T(5B_X)$ in $V^{**}$.
It also belongs to $V$, since
\[
 t_i:=T^{**}u_i=(Q_{b_1}^{**}u_i,\ldots,Q_{b_n}^{**}u_i,Q^{**}u_i)
 \byeq{eq:sparse-bidual}{=}(0,\ldots,0,e_i).
\]
It follows that
\[
 t_i\in V\cap\overline{T(5B_X)}^{\,w^*}
    =\overline{T(5B_X)}^{\,w}
    =\overline{T(5B_X)}^{\,\norm{\cdot}_V}.
\]
The weak-star closure is taken in $V^{**}$. Its intersection with $V$ is the weak closure in $V$, since
the restrictions to $V$ of the evaluations at elements of $V^*$ are exactly the continuous linear
functionals on $V$. The weak and norm topologies on $V$ have the same
continuous dual $V^*$. Since $T(5B_X)$ is convex, Mazur's theorem
\cite[Theorem~3.45]{FHHMZ} shows that its closures in these two
topologies coincide.
We can therefore choose $y_{i,n}\in 5B_X$ with $\norm{Ty_{i,n}-t_i}_V<1/n$,
as required in \eqref{eq:earlytimes}. Having chosen $y_{1,n},\ldots,y_{n,n}$, we
use the pointwise convergence of $Q_r$ to $Q$ on this finite set to choose a single
$b_{n+1}>b_n$ so that
\[
 \max_{i\leq n}\norm{(Q_r-Q)y_{i,n}}_\infty\leq\frac{1}{n}
                              \quad(r\geq b_{n+1}).
\]
This completes the induction. Let
\[
 A_l:=Q_{b_l}\quad(l\geq1),\quad
 Y_na:=\sum_{i=1}^n a_i y_{i,n}\quad(a\in c_{00}).
\]
Since $A_l=Q_{b_l}$, it follows from Step~2 that $A_l$ takes values in $\operatorname{span}\{e_1,\ldots,e_{b_l}\}$,
$\sup_l\norm{A_l}\leq 2(K+1)$ and $A_lx\to Qx$ for every $x\in X$.

\medskip\noindent\textbf{Step}~\textit{4.} Fix $m$ and $a\in\Sigma_m$. To estimate
the variation of $(A_lY_na)_l$, we compare this sequence with the sequence which is
zero for $l\leq n$ and equal to $a$ for $l>n$. Take $n$ with $\supp a\subseteq[1,n]$.
Since $|\supp a|\leq m$,
\begin{align*}
 \norm{Y_na}&\leq\sum_{i\in\supp a}|a_i|\norm{y_{i,n}}
       \byeq{eq:earlytimes}{\leq}5m\norm{a}_\infty,\\
 \norm{QY_na-a}_\infty
 &\leq\sum_{i\in\supp a}|a_i|\norm{Qy_{i,n}-e_i}_\infty
       \byeq{eq:earlytimes}{\leq}\frac{m\norm{a}_\infty}{n}.
\end{align*}
For $1\leq l\leq n$, we use the bound for $Q_{b_l}y_{i,n}$ in
\eqref{eq:earlytimes} for each $i\in\supp a$ to obtain
\[
 \norm{A_lY_na}_\infty\leq\sum_{i\in\supp a}|a_i|\norm{Q_{b_l}y_{i,n}}_\infty
       \byeq{eq:earlytimes}{\leq}\frac{m\norm{a}_\infty}{n}.
\]
This bound holds for $l=0$ as well, since $A_0=0$. For $n<l<\infty$ we have $b_l\geq b_{n+1}$.
Thus the choice of $b_{n+1}$ in Step~3 gives
\begin{align*}
 \norm{A_lY_na-a}_\infty \leq&\sum_{i\in\supp a}|a_i|\,\norm{(Q_{b_l}-Q)y_{i,n}}_\infty
                 +\norm{QY_na-a}_\infty\\
 \leq& \frac{2m\norm{a}_\infty}{n}.
\end{align*}
Since $A_\infty=Q$, the estimate also holds for $l=\infty$. Combining these estimates yields
\[
 \sup_{0\leq l\leq\infty}
 \norm{A_lY_na-\ind_{\{l>n\}}a}_\infty
 \leq \frac{2m\norm{a}_\infty}{n}.
\]
For $0\leq l\leq\infty$ put $d_l' = A_lY_na-\ind_{\{l>n\}}a$. If $0=j_0<\cdots<j_r\leq\infty$ and $r\leq m$, then
\begin{align*}
 \sum_{\nu=1}^r\norm{(A_{j_\nu}-A_{j_{\nu-1}})Y_na}_\infty
 &\leq \sum_{\nu=1}^r
 \big(\ind_{\{j_\nu>n\}}-\ind_{\{j_{\nu-1}>n\}}\big)\norm{a}_\infty\\
 &\quad+\sum_{\nu=1}^r
 \big(\norm{d_{j_\nu}'}_\infty+\norm{d_{j_{\nu-1}}'}_\infty\big)\\
 &\leq\norm{a}_\infty+\frac{4rm}{n}\norm{a}_\infty .
\end{align*}
Indeed, at most one of the intervals $(j_{\nu-1},j_\nu]$ satisfies $j_{\nu-1}\leq n<j_\nu$, and the
error at each endpoint is bounded by $2m\norm{a}_\infty/n$. Taking the supremum over the partitions in
\eqref{eq:sourcevariation}, we obtain
\[
 W_m(Y_na)\leq(1+\frac{4m^2}{n})\norm{a}_\infty.
\]
Together with $\norm{Y_na}/(5m)\leq\norm{a}_\infty$, this bounds $M_m(Y_na)$.
Recalling also the estimate for $QY_na-a$ at the beginning of Step~4, we have
\[
 M_m(Y_na)\leq(1+\frac{4m^2}{n})\norm{a}_\infty,\quad
 \norm{QY_na-a}_\infty\leq\frac{m}{n}\norm{a}_\infty.
\]
Letting $n\to\infty$ with $m$ and $a$ fixed proves \eqref{eq:sparselift}.

Finally, let $C_A:=\sup_{0\leq j\leq\infty}\norm{A_j}<\infty$. Each sum in \eqref{eq:sourcevariation}
is a seminorm, and each of its at most $m$ terms is at most $2C_A\norm{x}$.
The supremum $W_m$ of these sums is therefore a finite seminorm. Taking its maximum with
the norm $x\mapsto\norm{x}/(5m)$ gives a norm $M_m$ satisfying
\[
 \frac{\norm{x}}{5m}\leq M_m(x)
 \leq\max\{(5m)^{-1},2mC_A\}\norm{x}\quad(x\in X),
\]
which proves that $M_m$ is equivalent to the original norm.
This completes the proof of Lemma~\ref{lem:variationdomain}.
\end{proof}

\Needspace{9\baselineskip}
\section{Approximate liftings and the Lipschitz diameter}\label{sec:questions}

Let $Q$ and $M_m$ be as in Lemma~\ref{lem:variationdomain}.
If $R_{\mathrm L}(X)<\infty$, then \eqref{eq:pairdist} yields
a uniform bound on the Lipschitz distances between renormings of $X$.
We shall use this bound to obtain a fixed grid
$\mathcal G_k\subset B_{c_0}$ and, for each $m\ge1$, an approximate
lifting $s_m:\mathcal G_k\cap\Sigma_m\to X$ under $Q$. For neighboring
grid points $a,b$ with $|\supp a\cup\supp b|\le m$, the lifts
$s_m(a)$ and $s_m(b)$ will be close in the norm $M_m$.

We first show that the summation operator below admits no bounded
approximate lifting on the whole grid with small oscillation on
neighboring pairs. In Lemma~\ref{lem:gridtransfer} we use this fact
to rule out the existence of such a family $(s_m)$.

Let $E_j:=\operatorname{span}\{e_1,\ldots,e_j\}\subset c_0$ and
\[
 E:=\Big(\bigoplus_{j\geq1} E_j\Big)_{\ell_1},\quad
 T:E\to c_0,\quad T((v_j)_j):=\sum_{j\geq1}v_j.
\]
For $v=(v_j)\in E$ the series converges absolutely and
$\norm{Tv}_\infty\leq\sum_j\norm{v_j}_\infty=\norm{v}_E$. To see that $T$ is onto, fix $a\in c_0$ and
choose $0=j_0<j_1<\cdots$ with $\sup_{i>j_r}|a_i|\leq2^{-r}$ for $r\geq1$. Let
\[
 v_{j_r}:=\sum_{j_{r-1}<i\leq j_r}a_ie_i,\quad
 v_j:=0\quad\bigl(j\notin\{j_r:r\geq1\}\bigr).
\]
For $r\geq2$ we have $\norm{v_{j_r}}_\infty\leq\sup_{i>j_{r-1}}|a_i|\leq 2^{1-r}$. Consequently,
\[
 \norm{v}_E\leq\norm{a}_\infty+\sum_{r\geq2}2^{1-r}<\infty,\qquad
 \sum_{s=1}^r v_{j_s}=\sum_{i=1}^{j_r}a_ie_i\longrightarrow a
 \quad\hbox{in }c_0.
\]
This proves that $Tv=a$.

By Kalton's theorem \cite[Theorem~7.3]{K04}, a quotient map from a
stable Banach space onto $c_0$ has no uniformly continuous right
inverse on $B_{c_0}$. Acuaviva \cite[Theorems~2.3 and~3.1,
Propositions~4.1--4.3]{AcuBidual} uses an equivalent stable norm on
$E$ to obtain this obstruction for $T$. Together with a linear
isometric lifting of the canonical embedding of $c_0$ through $T^{**}$,
this gives lower bounds for the Lipschitz constants of retractions
from the biduals of certain renormings of $E$ onto the renormed spaces.
Here we need a quantitative obstruction for approximate liftings on
a discrete subset of $B_{c_0}$. For $k\in\N$, we define
\[
 D_k:=\{0,\frac{1}{k},\ldots,1\},\quad
 \mathcal G_k:=\{a\in c_{00}:a_i\in D_k\text{ for all }i\}.
\]
We call $a,b\in\mathcal G_k$ neighbors if $\norm{a-b}_\infty\leq 1/k$.
We show that no bounded choice of approximate lifts can have small oscillation on all neighboring pairs
in $\mathcal G_k$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:gridimpossible}
For each $k\in\N$, there is no bounded map $U:\mathcal G_k\to E$ satisfying
\begin{align*}
 \norm{TU(a)-a}_\infty\leq&\frac{1}{4} &&(a\in\mathcal G_k),\\
 \norm{U(a)-U(b)}_E\leq&\frac{1}{4}
        &&(a,b\in\mathcal G_k,\ \norm{a-b}_\infty\leq\frac{1}{k}).
\end{align*}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Suppose that a bounded map $U$ satisfies both inequalities of the lemma.
We shall construct two neighbors in $\mathcal G_k$ whose images under
$U$ are more than $1/4$ apart. We use the sums of initial segments
considered by Kalton in \cite[Example~5.6]{K04} and divide them by
$k$ so that the resulting vectors belong to $\mathcal G_k$.
For a $k$-element subset $A$ of $\N$, written $A\in[\N]^k$, put
\[
 x_A:=\frac{1}{k}\sum_{n\in A}\sum_{i=1}^n e_i,\quad
 \Phi(A):=U(x_A).
\]
For every $i$, we have $(x_A)_i=|A\cap[i,\infty)|/k$, so $x_A\in\mathcal G_k$. For $A=(a_i)_{i=1}^k$,
$B=(b_i)_{i=1}^k$ in increasing order, strict interlacing means
\[
 a_1<b_1<\cdots<a_k<b_k
 \quad\text{or}\quad b_1<a_1<\cdots<b_k<a_k.
\]
For such a pair the elements of $A$ and $B$ alternate on each tail, so
\[
 \norm{x_A-x_B}_\infty
 =\frac{1}{k}\sup_{i\geq1}
 \bigl|\,|A\cap[i,\infty)|-|B\cap[i,\infty)|\,\bigr|\leq\frac{1}{k}.
\]

It remains to choose strictly interlacing $A,B$ so that
$\norm{\Phi(A)-\Phi(B)}_E>1/4$. To this end, we extend $\Phi$ to
shorter tuples by descending induction on their length, ending with
the empty tuple. Suppose that $\Phi$ is defined on the increasing
tuples of length $p+1$, with $\norm{\Phi(s,n)}_E\leq
\sup_{a\in\mathcal G_k}\norm{U(a)}_E$ for each such tuple $(s,n)$.
For each increasing tuple $s$ of length $p<k$, choose a strictly increasing sequence
$(n_\nu(s))_\nu$ of integers larger than every entry of $s$ such that
\[
 \Phi(s)_j:=\lim_{\nu\to\infty}\Phi(s,n_\nu(s))_j
 \quad\text{in $E_j$ for each $j\geq1$},
\]
where $(s,n)$ denotes concatenation. Such a subsequence exists by a diagonal argument, since $E_j$ is
finite dimensional and $C:=\sup_{a\in\mathcal G_k}\norm{U(a)}_E<\infty$. At each stage of the
induction, for all $r\geq1$,
\[
 \sum_{j=1}^r\norm{\Phi(s)_j}_\infty
 =\lim_\nu\sum_{j=1}^r\norm{\Phi(s,n_\nu(s))_j}_\infty\leq C.
\]
Letting $r\to\infty$ gives $\Phi(s)\in E$ and $\norm{\Phi(s)}_E\leq C$.
This completes the induction. For the choice of the interlacing tuples we need
convergence on each fixed set of initial summands. Indeed, for fixed $r$,
\[
 \lim_{\nu\to\infty}\norm{\Pi_r(\Phi(s,n_\nu(s))-\Phi(s))}_E
 =\lim_{\nu\to\infty}\sum_{j=1}^r
 \norm{\Phi(s,n_\nu(s))_j-\Phi(s)_j}_\infty=0,
\]
where $\Pi_r$ denotes the projection onto the first $r$ summands of $E$.

Let $v:=\Phi(\varnothing)$ and fix $0<\varepsilon<1/8$. Since $Tv\in c_0$, choose $l$ with
$|(Tv)_l|<\varepsilon$. Put $\Pi_0=0$. We choose integers
\[
 l<a_1<b_1<\cdots<a_k<b_k,\quad
 0=r_0<r_1<\cdots<r_{2k}
\]
recursively. Let $A_i:=(a_1,\ldots,a_i)$, $B_i=(b_1,\ldots,b_i)$, and $A_0=B_0=\varnothing$. For
\[
 d_{2i-1}:=\Phi(A_i)-\Phi(A_{i-1}),\quad
 d_{2i}:=\Phi(B_i)-\Phi(B_{i-1}),
\]
we require
\[
 \norm{\Pi_{r_{t-1}}d_t}_E<\frac{\varepsilon}{4k},\quad
 \norm{(I-\Pi_{r_t})d_t}_E<\frac{\varepsilon}{4k}
 \quad(1\leq t\leq 2k).
\]
Suppose $r_{t-1}$ has been chosen. For $t=2i-1$ take $s=A_{i-1}$, and for
$t=2i$ take $s=B_{i-1}$. Choose $n_\nu(s)$ larger than $l$ and all preceding entries
of the two tuples so that
\[
 \norm{\Pi_{r_{t-1}}\big(\Phi(s,n_\nu(s))-\Phi(s)\big)}_E<\frac{\varepsilon}{4k}.
\]
Convergence on the first $r_{t-1}$ summands permits this choice of
$n_\nu(s)$. We take $a_i=n_\nu(s)$ for odd $t$ and $b_i=n_\nu(s)$ for
even $t$. This fixes $d_t$ with $\norm{\Pi_{r_{t-1}}d_t}_E<\varepsilon/(4k)$.
Since $d_t\in E$, the tails of its $\ell_1$-sum tend to zero. We may
therefore choose $r_t>r_{t-1}$ with
$\norm{(I-\Pi_{r_t})d_t}_E<\varepsilon/(4k)$.

Let $A:=A_k$, $B:=B_k$, and
\[
 w_t:=(\Pi_{r_t}-\Pi_{r_{t-1}})d_t,\quad
 u_A:=\sum_{i=1}^k w_{2i-1},\quad u_B:=\sum_{i=1}^k w_{2i}.
\]
By the choice of the cutoffs,
\[
 \sum_{t=1}^{2k}\norm{d_t-w_t}_E
 \leq\sum_{t=1}^{2k}\big(\norm{\Pi_{r_{t-1}}d_t}_E+
                    \norm{(I-\Pi_{r_t})d_t}_E\big)
 <2k\cdot\frac{2\varepsilon}{4k}=\varepsilon.
\]
The odd and even increments telescope to $\Phi(A)-v$ and $\Phi(B)-v$, respectively. Thus
\[
 \Phi(A)-v-u_A=\sum_{i=1}^k(d_{2i-1}-w_{2i-1}),\qquad
 \Phi(B)-v-u_B=\sum_{i=1}^k(d_{2i}-w_{2i}).
\]
The triangle inequality and the bound for $\sum_t\norm{d_t-w_t}_E$
give the first estimate below. For the second, observe that the odd
and even blocks $w_t$ are supported on disjoint intervals of summands
of the $\ell_1$-sum. Thus
\[
 \norm{\Phi(A)-v-u_A}_E+\norm{\Phi(B)-v-u_B}_E<\varepsilon,
 \quad \norm{u_A-u_B}_E=\norm{u_A}_E+\norm{u_B}_E.
\]
\Needspace{10\baselineskip}
Since $l<a_1$, we have $(x_A)_l=1$. The first assumption on $U$ gives
\[
 |(T\Phi(A))_l|\geq (x_A)_l-\norm{TU(x_A)-x_A}_\infty
                 \geq1-\frac14=\frac34.
\]
We first replace $\Phi(A)-v$ and $\Phi(B)-v$ by $u_A$ and $u_B$,
respectively, at a total cost of at most $\varepsilon$. Since $u_A$ and $u_B$
have disjoint supports, $\norm{u_A-u_B}_E\geq\norm{u_A}_E$. Using
$\norm{u_A}_E\geq\norm{\Phi(A)-v}_E-\varepsilon$,
$\norm{T}\leq1$ and $|(Tv)_l|<\varepsilon$, we obtain
\begin{align*}
 \norm{\Phi(A)-\Phi(B)}_E \geq&\norm{u_A-u_B}_E-\varepsilon\\
  =&\norm{u_A}_E+\norm{u_B}_E-\varepsilon\\
 \geq&\norm{\Phi(A)-v}_E-2\varepsilon\\
 \geq& |(T\Phi(A))_l-(Tv)_l|-2\varepsilon
 \geq \frac{3}{4}-3\varepsilon>\frac{1}{4}.
\end{align*}
On the other hand, $A$ and $B$ strictly interlace, so $\norm{x_A-x_B}_\infty\leq1/k$. By the second
assumption on $U$, $\norm{\Phi(A)-\Phi(B)}_E\leq1/4$, a contradiction.
This completes the proof of Lemma~\ref{lem:gridimpossible}.
\end{proof}

We now pass from the summation operator $T$ to the operator $Q$ of
Lemma~\ref{lem:variationdomain}. The grid $\mathcal G_k$ will remain
fixed while the bound $m$ on the size of the supports tends to infinity.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:gridtransfer}
Let $Q,A_j,b_j,M_m$ be as in Lemma~\ref{lem:variationdomain}, and fix $k\in\N$. There is no family of
maps $s_m:\mathcal G_k\cap\Sigma_m\to X$, $m\geq1$, with $s_m(0)=0$ for which both of the following
estimates hold
\begin{align}
 \norm{Qs_m(a)-a}_\infty\leq&\frac{1}{4},
                              \label{eq:gridright}\\
 M_m(s_m(a)-s_m(b))\leq&\frac{1}{4}
                              \label{eq:gridneighbor}
\end{align}
where \eqref{eq:gridright} holds on the entire domain and \eqref{eq:gridneighbor} holds whenever
$|\supp a\cup\supp b|\leq m$ and $\norm{a-b}_\infty\leq1/k$.
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Suppose that such maps $s_m$ exist. We shall use $s_m$ to construct
maps $U_{m,p}:D_k^p\to E$ for $1\le p\le m$. To obtain a single
lifting on $\mathcal G_k$ as $m\to\infty$, we need a bound independent
of $p$ and compatibility of the limiting maps under the addition of
a zero coordinate. This will allow us to apply Lemma~\ref{lem:gridimpossible}.

For $a\in\mathcal G_k\cap\Sigma_m$, let
\[
 a^{(r)}_i:=\max\{a_i-\frac{r}{k},0\}\quad(0\leq r\leq k).
\]
Every $a^{(r)}$ is supported in $\supp a$ and $\norm{a^{(r)}-a^{(r-1)}}_\infty\leq1/k$ for $r\geq1$.
Thus consecutive vectors satisfy both hypotheses of \eqref{eq:gridneighbor}. Since
$a^{(0)}=a$, $a^{(k)}=0$ and $s_m(0)=0$, telescoping along this path gives
\[
 M_m(s_m(a))\leq\sum_{r=1}^k
 M_m\big(s_m(a^{(r-1)})-s_m(a^{(r)})\big)\byeq{eq:gridneighbor}{\leq}\frac{k}{4}.
\]

Fix $m$. We choose coordinate indices $l_i$ in $c_0$ and indices
$r_j$ for the operators $A_{r_j}$ in \eqref{eq:sourcevariation}.
For each $p\le m$ the same partition will be used for all $a\in D_k^p$,
so that a single sum of increments estimates a difference of lifts.
Choose $l_1<\cdots<l_m$ and
$0=r_0<r_1<\cdots<r_{m-1}$ recursively, starting with $l_1=1$. Given $l_1,\ldots,l_j$ with $j<m$,
choose $r_j>r_{j-1}$ large enough that
\begin{equation}\label{eq:prefixbound}
 \left\|(Q-A_{r_j})s_m\left(\sum_{i=1}^j a_i e_{l_i}\right)
 \right\|_\infty<\frac{1}{m}
 \quad ((a_1,\ldots,a_j)\in D_k^j).
\end{equation}
There are only $(k+1)^j$ choices of $(a_1,\ldots,a_j)$, and $A_rx\to Qx$ for every $x\in X$. Thus we
may choose the same $r_j$ for all these choices. Next choose $l_{j+1}>\max\{l_j,b_{r_j}\}$.

For $1\leq p\leq m$ and $a=(a_1,\ldots,a_p)\in D_k^p$, let
\[
 x_a:=s_m\left(\sum_{i=1}^p a_i e_{l_i}\right),\quad
 \tau_j:=r_j\ (0\leq j<p),\quad \tau_p:=\infty.
\]
Define $U_{m,p}(a)\in E$ by setting its $j$th component equal to
\[
 \sum_{i=1}^j\big((A_{\tau_j}-A_{\tau_{j-1}})x_a\big)_{l_i}e_i
       \quad(1\leq j\leq p)
\]
and all later components equal to zero. The partition $(\tau_j)_{j=0}^p$ is independent of $a$ and has
$p\leq m$ increments. For each $j\leq p$ the map $z\mapsto\sum_{i=1}^j z_{l_i}e_i$ from $c_0$ to $E_j$
is a contraction. Hence, for $a,b\in D_k^p$,
\begin{align*}
 \norm{U_{m,p}(a)-U_{m,p}(b)}_E
 &\leq\sum_{j=1}^p\norm{(A_{\tau_j}-A_{\tau_{j-1}})(x_a-x_b)}_\infty
\\
 &\byeq{eq:sourcevariation}{\leq} W_m(x_a-x_b)\leq M_m(x_a-x_b).
\end{align*}
Since $x_0=0$ and $U_{m,p}(0)=0$, taking $b=0$ gives
$\norm{U_{m,p}(a)}_E\leq M_m(x_a)\leq k/4$.
Now suppose $\norm{a-b}_\infty\leq1/k$. The arguments of $s_m$ in $x_a$ and $x_b$
are at distance $\norm{a-b}_\infty$ and the union of their supports is contained in
$\{l_1,\ldots,l_p\}$. Since $p\leq m$,
\[
 \norm{U_{m,p}(a)-U_{m,p}(b)}_E\leq M_m(x_a-x_b)
 \byeq{eq:gridneighbor}{\leq}\frac14.
\]
For $2\leq i\leq p$, we have $\tau_{i-1}=r_{i-1}$ and $l_i>b_{r_{i-1}}$, whence
$(A_{\tau_{i-1}}x_a)_{l_i}=0$. For $i=1$ the same equality follows from $\tau_0=0$ and $A_0=0$.
Since the first $i-1$ components of $U_{m,p}(a)$ make no contribution to coordinate $i$,
summing the remaining increments gives
\begin{align*}
 (TU_{m,p}(a))_i
 &=\sum_{j=i}^p\big((A_{\tau_j}-A_{\tau_{j-1}})x_a\big)_{l_i}\\
 &=\big((A_\infty-A_{\tau_{i-1}})x_a\big)_{l_i}=(Qx_a)_{l_i}.
\end{align*}
Extend $a$ by zeros. Since $(TU_{m,p}(a))_i=0$ for $i>p$, the coordinate identities give
\begin{align*}
 \norm{TU_{m,p}(a)-a}_\infty
 &=\max_{i\leq p}|(Qx_a)_{l_i}-a_i|\\
 &\leq\left\|Qx_a-\sum_{i=1}^p a_i e_{l_i}\right\|_\infty
   \byeq{eq:gridright}{\leq}\frac14.
\end{align*}

We next compare $U_{m,p}(a)$ with $U_{m,p+1}(a,0)$ for $p<m$.
Appending a zero leaves the argument of $s_m$, and hence $x_a$,
unchanged. In the partition we replace the last increment
$Q-A_{r_{p-1}}$ by $A_{r_p}-A_{r_{p-1}}$ and $Q-A_{r_p}$.
Let $v:=(Q-A_{r_p})x_a$. The only possibly nonzero components of
$\Delta=U_{m,p+1}(a,0)-U_{m,p}(a)$ are
\[
 \Delta_p=-\sum_{i=1}^p v_{l_i}e_i,\quad
 \Delta_{p+1}=\sum_{i=1}^{p+1}v_{l_i}e_i.
\]
Since the norm of $E$ is the sum of the norms of the components,
\begin{align*}
 \norm{U_{m,p+1}(a,0)-U_{m,p}(a)}_E
 &=\norm{\Delta_p}_\infty+\norm{\Delta_{p+1}}_\infty\\
 &\leq2\norm{(Q-A_{r_p})x_a}_\infty\byeq{eq:prefixbound}{<}\frac{2}{m}.
\end{align*}
The choice of indices may depend on $m$. For fixed $p$, however, all the maps $U_{m,p}$, $m\geq p$,
take values in the same finite-dimensional sum of the first $p$ spaces $E_j$. The set $D_k^p$ is
finite, so the uniform bound $k/4$ permits us to pass to a subsequence on which $U_{m,p}(a)$ converges
in norm for every $a\in D_k^p$. Repeating this procedure for $p=1,2,\ldots$ and taking a diagonal
subsequence, we obtain a single sequence $m_\nu\to\infty$ along which the limits
\[
 U_p(a):=\lim_{\nu\to\infty}U_{m_\nu,p}(a)
 \quad(p\geq1,\ a\in D_k^p)
\]
exist in $E$. For fixed $p$ we have $m_\nu>p$ for all sufficiently
large $\nu$. Taking limits along this same subsequence in the estimate
comparing $U_{m_\nu,p+1}(a,0)$ and $U_{m_\nu,p}(a)$ gives
\[
 \norm{U_{p+1}(a,0)-U_p(a)}_E
 \leq\lim_{\nu\to\infty}\frac{2}{m_\nu}=0.
\]
Thus the map
\[
 U(a):=U_p(a_1,\ldots,a_p)
 \quad\text{whenever }a\in\mathcal G_k,\ \supp a\subseteq[1,p]
\]
is well defined, since any two such representations agree after finitely
many zeros are appended to the shorter one. Taking limits in
$\norm{U_{m_\nu,p}(a)}_E\le k/4$ for each fixed $p$ gives
$\sup_{a\in\mathcal G_k}\norm{U(a)}_E\leq k/4$. For $a,b\in\mathcal G_k$,
choose $p$ with $\supp a\cup\supp b\subseteq[1,p]$ and identify $a,b$
with their first $p$ coordinates. Since $T$ is continuous and both
lifts converge in $E$ along $(m_\nu)$, we obtain
\begin{align*}
 \norm{TU(a)-a}_\infty
 &=\lim_\nu\norm{TU_{m_\nu,p}(a)-a}_\infty\leq\frac14,\\
 \norm{U(a)-U(b)}_E
 &=\lim_\nu\norm{U_{m_\nu,p}(a)-U_{m_\nu,p}(b)}_E\leq\frac14
 \quad\text{if }\norm{a-b}_\infty\leq\frac1k.
\end{align*}
This contradicts Lemma~\ref{lem:gridimpossible}.
This completes the proof of Lemma~\ref{lem:gridtransfer}.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:JO11}]
Suppose first that $d:=\dim(X^{**}/X)<\infty$. Choose $u_1,\ldots,u_d\in X^{**}$ whose
cosets form a basis of $X^{**}/X$, with the convention that the span of the empty family is
$\{0\}$ if $d=0$. Then
\[
 X^{**}=X+\operatorname{span}\{u_1,\ldots,u_d\}.
\]
The sum of the separable space $X$ and the finite-dimensional span of
$u_1,\ldots,u_d$ is separable. Thus $X^{**}$ is a separable dual
space and has the RNP
\cite[p.~11]{KaltonSurvey}, and this property passes to the closed subspace $X$ of $X^{**}$.
By Proposition~\ref{prop:RNP},
\[
 R_{\mathrm L}(X)=\sup_{N\in\cN(X)}d_{\mathrm L}(X_N,X)
 \geq\sup_{N\in\cN(X)}\bl(X_N,X)=\el(X)=\infty.
\]

It remains to consider the case $\dim(X^{**}/X)=\infty$.
Suppose, to the contrary, that $R_{\mathrm L}(X)<\infty$.
We shall use \eqref{eq:pairdist} to construct maps $s_m$ satisfying
both \eqref{eq:gridright} and \eqref{eq:gridneighbor} for a single
integer $k$, contradicting Lemma~\ref{lem:gridtransfer}. Choose successively
\[
 D>R_{\mathrm L}(X)^2,\quad t:=100D,\quad \delta:=\frac{3}{t},\quad
 L\geq100tD,\quad k\geq \frac{L}{\delta},
\]
where $L,k$ are integers. Then $D>1$, $0<\delta<1$ and $1/k\leq\delta/L$. Fix $B,Z,\mathcal D,R$ as in
Lemma~\ref{lem:cutback} and $Q,(A_j),(b_j),(Y_n),(M_m)$ as in Lemma~\ref{lem:variationdomain}. In
particular, $k$, $B$ and $R$ are independent of $m$. For $m\geq1$, let
\[
 N_m(x):=\max\{\frac{M_m(x)}{t},\norm{Qx}_\infty\}.
\]
Taking $j_0=0$ and $j_1=\infty$ in the definition of $W_m$, we have
\[
 \norm{Qx}_\infty=\norm{(A_\infty-A_0)x}_\infty
 \byeq{eq:sourcevariation}{\leq} W_m(x)\leq M_m(x).
\]
Since $t>1$, this gives $M_m(x)/t\leq N_m(x)\leq M_m(x)$. Hence $N_m\in\cN(X)$ for each
$m$, and
\[
 d_{\mathrm L}(X_{N_m},X_B)\byeq{eq:pairdist}{\le} R_{\mathrm L}(X)^2<D.
\]
Choose a bi-Lipschitz bijection $f_m:X_{N_m}\to X_B$ with $\Lip(f_m)\Lip(f_m^{-1})<D$ and put
\[
 h_m(x):=\frac{f_m(x)-f_m(0)}{\Lip(f_m)}.
\]
Translation and multiplication by a nonzero scalar preserve surjectivity. Hence $h_m$ maps $X_{N_m}$
onto $X_B$ and $h_m(0)=0$. Since
\[
 \Lip(h_m)=1,\qquad \Lip(h_m^{-1})
 =\Lip(f_m)\Lip(f_m^{-1})<D,
\]
it follows that, for all $x,y\in X$,
\begin{equation}\label{eq:uniformh}
 D^{-1}N_m(x-y)\leq B(h_m(x)-h_m(y))\leq N_m(x-y).
\end{equation}

Fix $m$. Before passing to limits in the range of $h_m$, we compute
the limit of $N_m(Y_nc)$ in the domain. For $c\in\Sigma_m$,
\eqref{eq:sparselift} gives
\[
 \norm{QY_nc}_\infty\to\norm{c}_\infty,\qquad
 \limsup_n\frac{M_m(Y_nc)}{t}\leq\frac{\norm{c}_\infty}{t}.
\]
Consequently,
\begin{align*}
 \norm{c}_\infty
 &=\lim_n\norm{QY_nc}_\infty\leq\liminf_n N_m(Y_nc)\\
 &\leq\limsup_n N_m(Y_nc)
 \leq\max\left\{\frac{\norm{c}_\infty}{t},\norm{c}_\infty\right\}
 =\norm{c}_\infty.
\end{align*}
Thus $N_m(Y_nc)\to\norm{c}_\infty$. For $a\in\mathcal G_k\cap\Sigma_m$ put
$v_n(a):=h_m(Y_na)$. Since $h_m(0)=0$,
\[
 \limsup_n B(v_n(a))\byeq{eq:uniformh}{\leq}
 \lim_n N_m(Y_na)=\norm{a}_\infty\leq1.
\]
For each $a$ and $j$, the sequence $(H_jv_n(a))_n$ is bounded in the finite-dimensional space $H_jX$,
since $\norm{H_jv_n(a)}\leq B(v_n(a))$. There are only countably many pairs $(a,j)$, as $\mathcal G_k$
consists of finitely supported vectors with entries in a fixed finite set.
Enumerate the pairs and pass successively to subsequences on which the corresponding
coordinates converge. The resulting diagonal subsequence $(n_\nu)$ may depend on $m$
but is common to all pairs $(a,j)$. Thus the limit
\[
 z(a)_j:=\lim_{\nu\to\infty} H_jv_{n_\nu}(a)
 \quad(a\in\mathcal G_k\cap\Sigma_m,\ j\geq0)
\]
exists in $H_jX$. For $0\leq i\leq j$ we have
\[
 H_i z(a)_j=\lim_{\nu\to\infty}H_iH_jv_{n_\nu}(a)
           =\lim_{\nu\to\infty}H_iv_{n_\nu}(a)=z(a)_i.
\]
These identities give the compatibility of the coordinates of $z(a)$.
Identifying $v_n(a)$ with $(H_jv_n(a))_{j\geq0}$, we can now apply
the lower semicontinuity of $B$ for coordinatewise convergence to obtain
\[
 z(a)\in Z,\qquad B(z(a))\byeq{eq:target-lsc}{\leq}
 \liminf_{\nu\to\infty}B(v_{n_\nu}(a))\leq\norm{a}_\infty\leq1.
\]
In particular, $z(0)=0$.

Let $a,b\in\mathcal G_k\cap\Sigma_m$ with $|\supp a\cup\supp b|\leq m$. Then $a-b\in\Sigma_m$.
Since the subsequence
is common to $a$ and $b$, the $j$th coordinate of $v_{n_\nu}(a)-v_{n_\nu}(b)$ tends to
$z(a)_j-z(b)_j$. Applying lower semicontinuity to this difference and using
$Y_na-Y_nb=Y_n(a-b)$ gives
\begin{equation}\label{eq:limitclose}
 \begin{split}
 B(z(a)-z(b))&\byeq{eq:target-lsc}{\leq}\liminf_{\nu\to\infty}B(v_{n_\nu}(a)-v_{n_\nu}(b))\\
 &\byeq{eq:uniformh}{\leq}\liminf_{\nu\to\infty}N_m(Y_{n_\nu}(a-b))\\
 &\leq\limsup_{n\to\infty}N_m(Y_n(a-b))=\norm{a-b}_\infty.
 \end{split}
\end{equation}

We next verify that $z(a)$ belongs to the domain $\mathcal D$ of $R$.
We already have $B(z(a))\le1$. To estimate the distance from $z(a)$ to
$X$, fix $r$ and regard $v_r(a)$ as an element of $Z$. The sequence
$(v_{n_\nu}(a)-v_r(a))_\nu$ is $B$-bounded and its $j$th coordinate
converges to $z(a)_j-H_jv_r(a)$ for every $j$. In \eqref{eq:limitclose}
both terms varied with $\nu$. Here we keep $v_r(a)$ fixed and apply
lower semicontinuity to the differences $v_{n_\nu}(a)-v_r(a)$. Thus
\begin{align*}
 B(z(a)-v_r(a))&\byeq{eq:target-lsc}{\leq}\liminf_{\nu\to\infty} B(v_{n_\nu}(a)-v_r(a))\\
 &\byeq{eq:uniformh}{\leq}\liminf_{\nu\to\infty}N_m(Y_{n_\nu}a-Y_ra)\\
 &\leq\limsup_{n\to\infty}N_m(Y_na-Y_ra)\\
 &\leq\max\left\{\frac{\norm{a}_\infty+M_m(Y_ra)}{t},\norm{a-QY_ra}_\infty\right\}.
\end{align*}
Indeed, for the two terms in the definition of $N_m$ we have
\begin{align*}
 \limsup_n M_m(Y_na-Y_ra)
 &\leq\limsup_n M_m(Y_na)+M_m(Y_ra)
  \byeq{eq:sparselift}{\leq}\norm{a}_\infty+M_m(Y_ra),\\
 \lim_n\norm{Q(Y_na-Y_ra)}_\infty&\byeq{eq:sparselift}{=}\norm{a-QY_ra}_\infty.
\end{align*}
We now take the limit superior as $r\to\infty$. By \eqref{eq:sparselift},
$\limsup_r M_m(Y_ra)\le\norm{a}_\infty$ and $QY_ra\to a$.
Substituting these bounds in the maximum above gives
\[
 \limsup_{r\to\infty}B(z(a)-v_r(a))
 \leq\max\left\{\frac{2\norm{a}_\infty}{t},0\right\}\leq\frac{2}{t}<\delta.
\]
Since the limit superior is strictly less than $\delta$, we have
$B(z(a)-v_r(a))\le\delta$ for every sufficiently large $r$. Thus
$z(a)\in\mathcal D$ and \eqref{eq:cutanchor} applies with $y=v_r(a)$
for all such $r$. The threshold for $r$ may depend on $a$ and $m$.

Although $z(a)$ need not belong to $X$, its image $Rz(a)$ belongs to $X_B$.
Since $h_m$ is a bijection onto $X_B$, there is a unique preimage of $Rz(a)$ under $h_m$.
Define
\[
 s_m:\mathcal G_k\cap\Sigma_m\to X,\quad
 s_m(a):=h_m^{-1}(Rz(a)).
\]
Since $z(0)=0$, $R0=0$ and $h_m(0)=0$, we have $s_m(0)=0$. To verify \eqref{eq:gridright},
use $h_m(s_m(a))=Rz(a)$ and $h_m(Y_ra)=v_r(a)$. For every sufficiently large $r$,
\begin{align*}
 \norm{Qs_m(a)-a}_\infty
 &\leq\norm{Q(s_m(a)-Y_ra)}_\infty+\norm{QY_ra-a}_\infty\\
 &\leq N_m(s_m(a)-Y_ra)+\norm{QY_ra-a}_\infty\\
 &\byeq{eq:uniformh}{\leq}D B(Rz(a)-v_r(a))+\norm{QY_ra-a}_\infty\\
 &\byeq{eq:cutanchor}{\leq}D\Big(4\delta+\frac{4}{L}\Big)+\norm{QY_ra-a}_\infty.
\end{align*}
By \eqref{eq:sparselift}, $\norm{QY_ra-a}_\infty\to0$ as $r\to\infty$.
Since $s_m(a)$ is independent of $r$, we may take the limit in this
upper bound. Using $\delta=3/t$, $t=100D$ and $L\ge100tD$, we obtain
\[
 \norm{Qs_m(a)-a}_\infty\leq D\Big(4\delta+\frac{4}{L}\Big)
 \leq\frac{12}{100}+\frac{4}{100t}<\frac{1}{4}.
\]
To verify \eqref{eq:gridneighbor}, let $a,b\in\mathcal G_k\cap\Sigma_m$
satisfy $|\supp a\cup\supp b|\leq m$ and $\norm{a-b}_\infty\leq1/k$.
The support condition permits us to apply \eqref{eq:limitclose}, and
the distance condition then gives
\[
 B(z(a)-z(b))\byeq{eq:limitclose}{\leq}\norm{a-b}_\infty\leq\frac1k\leq\frac{\delta}{L},
\]
so the hypothesis of \eqref{eq:cutclose} holds. Since $M_m\leq tN_m$,
\begin{align*}
 M_m(s_m(a)-s_m(b))&\leq tN_m(s_m(a)-s_m(b))\\
 &\byeq{eq:uniformh}{\leq}tD B(Rz(a)-Rz(b))\\
 &\byeq{eq:cutclose}{\leq}tD\Big(B(z(a)-z(b))+\frac{10}{L}\Big)\\
 &\leq tD\Big(\frac1k+\frac{10}{L}\Big)
 \leq\frac{11tD}{L}\leq\frac{11}{100}<\frac14,
\end{align*}
where we used $\delta<1$ and $L\geq100tD$. The subsequence used to define $z(a)$ may change with $m$.
However, $k$, $Q$ and the sequence $(A_j)$ were fixed before $m$ was chosen.
Thus for every $m$ the map $s_m$ satisfies \eqref{eq:gridright} and \eqref{eq:gridneighbor}
with the same $k$, contrary to Lemma~\ref{lem:gridtransfer}.

We have proved $R_{\mathrm L}(X)=\infty$ in both cases. By \eqref{eq:radius}, for each $K>1$ there is
an $N\in\cN(X)$ with $d_{\mathrm L}(X,X_N)>K$. Since $X_N\cong X$, the isomorphism class of $X$ has
infinite Lipschitz diameter. Moreover, the identity from $X$ onto $X_N$ is bi-Lipschitz.
Thus the class of Banach spaces $Y$ bi-Lipschitz equivalent to $X$
contains all the spaces $X_N$. It follows that $d_{\mathrm L}(X,Y)$
is unbounded on this class as well. This answers both parts of
Problem~\ref{prob:distance}.
This completes the proof of Theorem~\ref{thm:JO11}.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}\label{rem:onto}
For a bi-Lipschitz embedding $h_m$ the point $Rz(a)$ need not lie in $h_m(X)$, so the formula for $s_m$
may be undefined. The distinction between embeddings and bijections already arises for $c_0$. By
\cite[p.~435]{JO} and \eqref{eq:c0upper}, respectively,
\[
 R_{\mathrm L}(c_0)=\infty,\quad \EL(c_0)\leq2.
\]
We explain why \cite[Proposition~3.2]{GKL}, stated for a prescribed
distortion $\lambda>1$, gives a bound on $d(c_0,Y)$ depending only
on $K$ whenever $d_{\mathrm L}(c_0,Y)<K$. Here $Y$ is a Banach
space and $K>1$. By the definition of $d_{\mathrm L}$, we may choose
a bi-Lipschitz bijection $U:Y\to c_0$ with $\dist(U)<K$.
For $t\geq1$, put
$D_t x=(t x_1,x_2,x_3,\ldots)$. Then
\[
 t=\dist(D_t)\leq\dist(D_t\circ U)\dist(U^{-1}).
\]
Moreover, $t\mapsto\dist(D_t\circ U)$ is continuous, since for $s,t\geq1$ we have
\[
 \Lip(D_t\circ U)\leq\max\{1,t/s\}\Lip(D_s\circ U),\qquad
 \Lip((D_t\circ U)^{-1})\leq\max\{1,s/t\}\Lip((D_s\circ U)^{-1}),
\]
and the same inequalities hold with $s,t$ interchanged. At $t=1$ we have
$\dist(D_1\circ U)<K$, whereas $\dist(D_t\circ U)\ge t/\dist(U^{-1})$
tends to infinity. The intermediate value theorem gives $t\ge1$ with
$\dist(D_t\circ U)=K$. Since $D_t\circ U$ maps $Y$ onto $c_0$,
\cite[Proposition~3.2]{GKL} applies with $\lambda=K$ and yields
$d(c_0,Y)\leq F(K)$, where $F$ is the function in that proposition.
This argument requires no monotonicity of $F$.
\end{remark}

\Needspace{9\baselineskip}
\section{Lower bounds for Lipschitz distortion}\label{sec:quantdiam}

We now give quantitative versions of Theorem~\ref{thm:JO11} without
assuming separability. We prescribe the norm on a finite-dimensional
subspace of $X$ and obtain lower bounds in terms of its dimension.

If $X$ has finite cotype, the lower bound holds for all bi-Lipschitz
embeddings of the renormed space into $X$. When $X^*$ has finite
cotype or $X$ has local unconditional structure, we use surjectivity
to obtain a factorization of the identity on the prescribed subspace.

\Needspace{7\baselineskip}
\subsection{Spaces of finite cotype}
We begin with a bi-Lipschitz embedding of $\ell_\infty^n$ into $X$.
To obtain the corresponding renorming, we extend the norm of
$\ell_\infty^n$ from an $n$-dimensional subspace of $X$ by
Lemma~\ref{lem:normextension}\textup{(i)}.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:cotype}
Let $X$ be an infinite-dimensional Banach space of Rademacher cotype $q<\infty$, where $q\geq2$. Let
$C_q(X)$ be a constant such that
\[
 \left(\sum_j\norm{x_j}^q\right)^{\frac{1}{q}}
 \leq C_q(X)\left(\mathbb E_\varepsilon
          \left\|\sum_j\varepsilon_jx_j\right\|^2\right)^{\frac{1}{2}}
\]
for all finite sequences $(x_j)$ in $X$, where the $\varepsilon_j$ are independent symmetric signs.
Then for every $n\geq1$, there is an equivalent norm $M_n$ on $X$ such that
\begin{equation}\label{eq:cotypelower}
 \bl(X_{M_n},X)\geq\frac{n^{\frac{1}{q}}}{C_q(X)}.
\end{equation}
In particular, $\el(X)=\infty$.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}
Fix $n\geq1$. For embeddings of a finite-dimensional Banach space into
an arbitrary Banach space, the infimum of the distortions is unchanged
if one restricts to linear embeddings. Indeed, if $h:E\to X$ is a
bi-Lipschitz embedding of a nonzero finite-dimensional space $E$
with $\dist(h)=D_0$, then its restriction to every finite subset of
$E$ whose distinct points are at least one unit apart has distortion
at most $D_0$. By the theorem of Heinrich and Mankiewicz
\cite[Theorem~6.11, p.~250]{HM} (see also \cite[pp.~818--820]{GNS}),
for every $\varepsilon>0$ there is a linear embedding of $E$ into $X$
with distortion at most $D_0+\varepsilon$. Letting $\varepsilon\downarrow0$
and taking the infimum over $h$ gives one inequality. The reverse
inequality holds since every linear isomorphic embedding is
bi-Lipschitz. No Radon--Nikod\'ym property of $X$ is required here.
For the domain $\ell_\infty^n$ we give a direct proof of the lower bound by
smoothing the embedding and integrating the cotype inequality over
the unit cube.

Let $f:\ell_\infty^n\to X$ be a bi-Lipschitz embedding, and put $D:=\dist(f)$.
Replacing $f$ by $f/\Lip(f)$ multiplies the Lipschitz constants of $f$ and its inverse by
reciprocal factors. Thus we may assume that
\[
 D^{-1}\norm{x-y}_\infty
 \leq\norm{f(x)-f(y)}\leq\norm{x-y}_\infty.
\]
Fix $0<\delta<1/(2D)$ and choose a nonnegative smooth function $\varphi_\delta$ of integral one
supported in $\delta B_{\ell_\infty^n}$. Since $f$ is continuous and $\R^n$ is separable,
the range of $f$ is contained in a separable closed linear subspace. Thus $f$ is strongly
measurable and bounded on compact sets. Define the Bochner convolution
\[
 g(x):=\int_{\R^n} f(x-y)\varphi_\delta(y)\,dy
     =\int_{\R^n} f(y)\varphi_\delta(x-y)\,dy.
\]
Let $K$ be a compact subset of $\R^n$. For $x\in K$ the kernel $\varphi_\delta(x-y)$ and all
its derivatives vanish outside $K+\delta B_{\ell_\infty^n}$ as functions of $y$.
To estimate their difference quotients, put
\[
 K':=K+(1+\delta)B_{\ell_\infty^n},\qquad M:=\sup_{y\in K'}\norm{f(y)}<\infty.
\]
For every multi-index $\alpha$, $x\in K$ and $0<|h|\leq1$, the mean value theorem gives
\[
 \norm{f(y)}
 \left|\frac{\partial^\alpha\varphi_\delta(x+he_j-y)-\partial^\alpha\varphi_\delta(x-y)}{h}\right|
 \leq M\norm{\partial^{\alpha+e_j}\varphi_\delta}_\infty\ind_{K'}(y).
\]
The right-hand side is integrable and independent of $h$.
By the dominated convergence theorem for the Bochner integral, we may
differentiate under the integral sign in norm. The same integrable
majorant and the continuity of the derivatives of the kernel give
the continuity of each resulting integral.
Proceeding by induction on $|\alpha|$, we see that $g$ is smooth. In particular,
\[
 \partial_jg(x)=\int_{\R^n}f(y)\partial_j\varphi_\delta(x-y)\,dy.
\]
For the Lipschitz and approximation estimates, return to the first integral defining $g$.
Using $\Lip(f)=1$ and $\int\varphi_\delta=1$ gives
\begin{align*}
 \norm{g(x)-g(z)}
 &\leq\int_{\R^n}\norm{f(x-y)-f(z-y)}\varphi_\delta(y)\,dy\\
 &\leq\int_{\R^n}\norm{x-z}_\infty\varphi_\delta(y)\,dy=\norm{x-z}_\infty,\\
 \norm{g(x)-f(x)}
 &\leq\int_{\R^n}\norm{f(x-y)-f(x)}\varphi_\delta(y)\,dy\\
 &\leq\int_{\R^n}\norm{y}_\infty\varphi_\delta(y)\,dy\leq\delta.
\end{align*}
In particular, for every $h\in\R^n$,
\[
 \norm{Dg(x)h}=\lim_{t\to0}\frac{\norm{g(x+th)-g(x)}}{|t|}
 \leq\norm{h}_\infty.
\]
Thus the uniform approximation of $f$ by $g$ and the bound for the
directional derivatives of $g$ give
\[
 \sup_x\norm{g(x)-f(x)}\leq\delta,\quad
 \norm{Dg(x):\ell_\infty^n\to X}\leq1.
\]
For each $x$, apply the cotype inequality to $\partial_jg(x)=Dg(x)e_j$, $1\leq j\leq n$.
Raising the resulting inequality to the $q$th power gives
\[
 \sum_{j=1}^n\norm{\partial_jg(x)}^q
 \leq C_q(X)^q
 \left(\mathbb E_\varepsilon
 \norm{Dg(x)\varepsilon}^2\right)^{\frac{q}{2}}
 \leq C_q(X)^q,
\]
where we used
\[
 \sum_{j=1}^n\varepsilon_j\partial_jg(x)
 =Dg(x)\Big(\sum_{j=1}^n\varepsilon_je_j\Big),\qquad
 \Big\|\sum_{j=1}^n\varepsilon_je_j\Big\|_\infty=1
\]
for every choice of signs.

We next obtain a lower bound for the integral of each term
$\norm{\partial_jg(x)}^q$ in the cotype estimate. Fix $1\leq j\leq n$
and put $Q=[0,1]^n$. For $x\in Q$ with $x_j=0$, the fundamental
theorem of calculus along the segment from $x$ to $x+e_j$ gives
\[
 g(x+e_j)-g(x)=\int_0^1\partial_jg(x+te_j)\,dt.
\]
The endpoints $x$ and $x+e_j$ are at distance one. Hence
$\norm{f(x+e_j)-f(x)}\geq D^{-1}$. We subtract the approximation errors
at both endpoints and apply H\"older's inequality on $[0,1]$ with
exponents $q$ and $q/(q-1)$. This gives
\begin{align*}
 D^{-1}-2\delta
 &\leq\norm{f(x+e_j)-f(x)}-\norm{g(x+e_j)-f(x+e_j)}-\norm{g(x)-f(x)}\\
 &\leq\norm{g(x+e_j)-g(x)}\leq\int_0^1\norm{\partial_jg(x+te_j)}\,dt\\
 &\overset{\text{\scriptsize H\"older}}{\leq}
 \left(\int_0^1\norm{\partial_jg(x+te_j)}^q\,dt\right)^{\frac{1}{q}}.
\end{align*}
Since $D^{-1}-2\delta>0$, we may raise both sides to the $q$th power. For $n\geq2$,
write $x^{(j)}(t)$ for the vector obtained by inserting $t$ in the $j$th position of
$x'\in[0,1]^{n-1}$. Taking $x=x^{(j)}(0)$, integrating with respect to
$x'$ and applying Fubini's theorem, we obtain
\begin{align*}
 (D^{-1}-2\delta)^q
 &\leq \int_{[0,1]^{n-1}}\int_0^1
 \norm{\partial_jg(x^{(j)}(t))}^q\,dt\,dx'\\
  &\overset{\text{\scriptsize Fubini}}{=}\int_Q\norm{\partial_jg(x)}^q\,dx.
\end{align*}
For $n=1$ we take $x=0$ and $j=1$ in the estimate on the segment
$[0,1]$ and raise both sides to the $q$th power. This gives the same
lower bound for the integral over $Q$. Summing the lower bounds over
$j$ and integrating the pointwise cotype estimate over $Q$, which has
volume one, we obtain
\[
 n(D^{-1}-2\delta)^q
 \leq\int_Q\sum_{j=1}^n\norm{\partial_jg(x)}^q\,dx
 \leq C_q(X)^q.
\]
Although $g$ depends on $\delta$, the constants $D$ and $C_q(X)$ do not.
Letting $\delta\downarrow0$ gives $nD^{-q}\leq C_q(X)^q$.
Since $D=\dist(f)$ and $f$ was arbitrary,
\[
 \bl(\ell_\infty^n,X)=\inf_f\dist(f)\geq \frac{n^{\frac{1}{q}}}{C_q(X)}.
\]

To transfer this lower bound to a renorming of $X$, choose an $n$-dimensional subspace $F$ of $X$
with basis $(v_j)_{j=1}^n$. On $F$ put
\[
 p_n\left(\sum_{j=1}^n a_jv_j\right):=\max_{1\leq j\leq n}|a_j|.
\]
Since $F$ is finite dimensional, $p_n$ is equivalent to the original norm on this subspace. By
Lemma~\ref{lem:normextension}\textup{(i)}, $p_n$ extends to an equivalent norm $M_n$ on $X$.
For every bi-Lipschitz embedding $h:X_{M_n}\to X$, the inverse of $h|_F$ is $h^{-1}|_{h(F)}$.
Consequently,
\[
 \dist(h|_F)=\Lip(h|_F)\Lip(h^{-1}|_{h(F)})\leq\Lip(h)\Lip(h^{-1})=\dist(h).
\]
The map $(a_j)_{j=1}^n\mapsto\sum_{j=1}^n a_jv_j$ is a linear isometry of $\ell_\infty^n$
onto $(F,p_n)$. Taking the infimum over $h$, we conclude that
\[
 \bl(X_{M_n},X)\geq\bl((F,p_n),X)
 =\bl(\ell_\infty^n,X)\geq\frac{n^{\frac{1}{q}}}{C_q(X)},
\]
which proves \eqref{eq:cotypelower}. Finally, for each $n\geq1$,
\[
 \el(X)\byeq{eq:lambda}{\geq}\bl(X_{M_n},X)
        \byeq{eq:cotypelower}{\geq}\frac{n^{1/q}}{C_q(X)}.
\]
As $q<\infty$, the right-hand side tends to infinity with $n$. Thus $\el(X)=\infty$.
This completes the proof of Theorem~\ref{thm:cotype}.
\end{proof}

The estimate in Theorem~\ref{thm:cotype} does not require the RNP.
On the other hand, the absence of a linear copy of $c_0$ does not
imply finite cotype. For example, the space
\[
 H:=\left(\bigoplus_{n=1}^{\infty}\ell_\infty^n\right)_{\ell_2}
\]
is reflexive as an $\ell_2$-sum of finite-dimensional spaces. Hence it contains no linear copy of
$c_0$. For the coordinate vectors in the $n$th summand we have
\[
 \left(\sum_{j=1}^n\norm{e_j}^q\right)^{\frac{1}{q}}=n^{\frac{1}{q}},\quad
 \left\|\sum_{j=1}^n\varepsilon_j e_j\right\|=1
\]
for every choice of signs. Thus cotype $q<\infty$ would imply $n^{1/q}\leq C_q(H)$ for every $n$, a contradiction.

\Needspace{7\baselineskip}
\subsection{Finite-dimensional factorizations and cotype of the dual}

Suppose now that $X^*$ has finite cotype. To apply the cotype
inequality in $X^*$ we need a linear factorization of the identity on
a finite-dimensional space. Following the argument for complemented
subspaces in \cite[p.~424]{JO}, we shall first obtain a Lipschitz
factorization from a bi-Lipschitz bijection.

The following lemma allows us to pass to a linear factorization
through a finite sum. For a Banach space $Z$, put
\[
 \ell_2^m(Z):=\Big(\bigoplus_{i=1}^m Z\Big)_{\ell_2},\quad
 \norm{(z_i)_{i=1}^m}_{\ell_2^m(Z)}
   :=\Big(\sum_{i=1}^m\norm{z_i}^2\Big)^{\frac{1}{2}}.
\]
In the applications of the next lemma, the intermediate space $Z$
will be a separable subspace of $X$ containing the range of the
first Lipschitz map.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:finitefactor}
Let $E$ and $Z$ be Banach spaces, with $E$ finite dimensional and $Z$ separable. Suppose that $u:E\to
Z$ and $v:Z\to E$ are Lipschitz maps with $v\circ u=\Id_E$. Let $(F_j)$ be an increasing sequence of
finite-dimensional subspaces whose union is dense in $Z$. For each $D>\Lip(u)\Lip(v)$, there are
integers $j,m$ and linear operators
\[
 A:E\to\ell_2^m(Z),\quad B:\ell_2^m(Z)\to E
\]
such that
\[
 A(E)\subseteq\ell_2^m(F_j),\quad BA=\Id_E,\quad \norm{A}\norm{B}<D.
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
If $E=\{0\}$, the assertion follows by taking $m=j=1$ and $A=B=0$. Assume $E\ne\{0\}$, and choose
$\lambda>1$ such that $\lambda\Lip(u)\Lip(v)<D$. Put
\[
 u_0(x):=u(x)-u(0),\qquad v_0(z):=v(z+u(0)).
\]
Then $u_0(0)=v_0(0)=0$ and $v_0(u_0(x))=v(u(x))=x$ for every $x\in E$. Translation
preserves both Lipschitz constants. Here the domain $E$ is finite dimensional,
the intermediate space $Z$ is separable and the range $E$, being finite dimensional, has the RNP.
Applying the theorem of Johnson, Maurey and Schechtman
\cite[Theorem~2]{JMS} to the factorization $v_0\circ u_0=\Id_E$
therefore gives linear maps
\[
 E\xrightarrow{T_1}L_\infty([0,1];Z)
 \xrightarrow{\iota}L_1([0,1];Z)\xrightarrow{T_2}E,
\]
where $\iota$ is the natural inclusion and
\[
 T_2\iota T_1=\Id_E,\quad
 \norm{T_1}\norm{T_2}\leq\lambda\Lip(u)\Lip(v)<D.
\]
To obtain the $\ell_2$-sum in the conclusion, we first factor the
inclusion $\iota$ through $L_2([0,1];Z)$. Since $[0,1]$ has measure
one, for every $g\in L_\infty([0,1];Z)$ we have
\[
 \norm{g}_{L_1(Z)}\leq\norm{g}_{L_2(Z)}\leq\norm{g}_{L_\infty(Z)}.
\]
Write $\iota_{p,q}:L_p([0,1];Z)\to L_q([0,1];Z)$ for the inclusion when $p\geq q$. Let
\[
 A_0:=\iota_{\infty,2}T_1,\quad B_0:=T_2\iota_{2,1}.
\]
Both inclusions are contractions. Since $\iota_{2,1}\iota_{\infty,2}=\iota$, it follows that
\[
 B_0A_0=T_2\iota_{2,1}\iota_{\infty,2}T_1=T_2\iota T_1=\Id_E,\qquad
 \norm{A_0}\norm{B_0}\leq\norm{T_1}\norm{T_2}<D.
\]

To replace $L_2([0,1];Z)$ by a finite sum, approximate $A_0$ by an operator taking
values in the simple functions on a common finite partition. The
function $\eta\mapsto(\norm{A_0}+\eta)\norm{B_0}/(1-\eta\norm{B_0})$
is continuous at $\eta=0$, where its value is $\norm{A_0}\norm{B_0}<D$.
We can therefore choose $\eta>0$ so small that $\eta\norm{B_0}<1$ and
\[
 \frac{(\norm{A_0}+\eta)\norm{B_0}}{1-\eta\norm{B_0}}<D.
\]
Let $(u_r)_{r=1}^d$ be a basis of $E$, with coordinate functionals $(u_r^*)_{r=1}^d$, and let
$c:=\sum_r\norm{u_r^*}$. For each $r$, choose a simple function $h_r$ such that
\[
 \norm{h_r-A_0u_r}_{L_2(Z)}<\eta/(2c).
\]
Replace each of the finitely many values of $h_r$ by a vector in $\bigcup_j F_j$ at distance less than
$\eta/(2c)$ from that value. For the resulting simple function $g_r$, we have
\[
 \norm{g_r-h_r}_{L_2(Z)}\leq\norm{g_r-h_r}_{L_\infty(Z)}<\eta/(2c).
\]
Thus $\norm{g_r-A_0u_r}_{L_2(Z)}<\eta/c$ by the triangle inequality.
Define the linear map $S:E\to L_2([0,1];Z)$ by $Su_r=g_r$ for $1\leq r\leq d$. Then
\[
 Sx=\sum_{r=1}^d u_r^*(x)g_r,\qquad
 (S-A_0)x=\sum_{r=1}^d u_r^*(x)(g_r-A_0u_r).
\]
Consequently,
\[
 \norm{S-A_0}
 \leq \sum_{r=1}^d\norm{u_r^*}\norm{g_r-A_0u_r}_{L_2(Z)}<\eta.
\]
The functions $g_1,\dots,g_d$ take only finitely many values altogether. Since the spaces
$F_j$ are increasing, one $F_j$ contains all these values. Let $(C_i)_{i=1}^m$ be the common
refinement of their level sets, omitting cells of measure zero. These cells partition $[0,1]$
up to a null set, and $Sx$ is constant almost everywhere on each $C_i$, with value in $F_j$.

Replacing $A_0$ by $S$ gives the required restriction on the range,
but we may have $B_0S\ne\Id_E$. To obtain a left inverse of $S$
without losing the strict bound $D$, observe that
\[
 \norm{\Id_E-B_0S}=\norm{B_0(A_0-S)}\leq\eta\norm{B_0}<1.
\]
Hence $B_0S$ is invertible. Expanding its inverse in a Neumann series gives
\[
 (B_0S)^{-1}=\sum_{k\geq0}(\Id_E-B_0S)^k,\quad
 \norm{(B_0S)^{-1}}\leq\frac{1}{1-\eta\norm{B_0}}.
\]
Using this bound for $\norm{(B_0S)^{-1}}$, the estimate
$\norm{S}\leq\norm{A_0}+\norm{S-A_0}<\norm{A_0}+\eta$ and the choice
of $\eta$, we obtain
\[
 \norm{S}\,\norm{(B_0S)^{-1}}\,\norm{B_0}
 \leq \frac{(\norm{A_0}+\eta)\norm{B_0}}{1-\eta\norm{B_0}}<D.
\]
It remains to identify the subspace of functions constant on the cells $C_i$ with
$\ell_2^m(Z)$. Writing $|C_i|$ for the Lebesgue measure of $C_i$, put
\[
 W:\ell_2^m(Z)\to L_2([0,1];Z),\quad
 W(z_1,\ldots,z_m):=\sum_{i=1}^m |C_i|^{-\frac{1}{2}}\ind_{C_i}z_i.
\]
Then $W$ maps onto the subspace of functions constant on each cell and is an isometry, since
\[
 \norm{W(z_1,\ldots,z_m)}_{L_2(Z)}^2
 =\sum_{i=1}^m |C_i|\,|C_i|^{-1}\norm{z_i}^2
 =\sum_{i=1}^m\norm{z_i}^2.
\]
In fact, if $g$ takes the value $z_i$ almost everywhere on $C_i$, then
\[
 W^{-1}g=(|C_i|^{1/2}z_i)_{i=1}^m.
\]
In particular, $S(E)\subseteq W(\ell_2^m(F_j))$. We may therefore define
\[
 A:=W^{-1}S,\quad B:=(B_0S)^{-1}B_0W.
\]
Since $S(E)\subseteq W(\ell_2^m(F_j))$, we have
$A(E)\subseteq\ell_2^m(F_j)$. Moreover, $WA=S$ and $W$ is an isometry,
so $\norm{A}=\norm{S}$. The identity $WA=S$ and the bound for
$\norm{S}\,\norm{(B_0S)^{-1}}\,\norm{B_0}$ now give
\begin{align*}
 BA&=(B_0S)^{-1}B_0WA=(B_0S)^{-1}B_0S=\Id_E,\\
 \norm{A}\norm{B}&\leq\norm{S}\,\norm{(B_0S)^{-1}}\,\norm{B_0}\norm{W}
                  =\norm{S}\,\norm{(B_0S)^{-1}}\,\norm{B_0}<D.
\end{align*}
This completes the proof of Lemma~\ref{lem:finitefactor}.
\end{proof}

We next construct the Lipschitz factorizations to which we shall apply Lemma~\ref{lem:finitefactor}.
Let $X$ be infinite dimensional and $E$ nonzero and finite dimensional. Choose a subspace of $X$ with
basis $(x_i)_{i=1}^d$, where $d:=\dim E$. The coordinate functionals
on this subspace are bounded since it is finite dimensional. By the
Hahn--Banach theorem \cite[Theorem~2.2]{FHHMZ}, they extend to
functionals $x_i^*\in X^*$ with $x_i^*(x_j)=\delta_{ij}$. Then
\[
 Px:=\sum_{i=1}^d x_i^*(x)x_i,\quad P^2=P,\quad \dim PX=d.
\]
Choose a linear isomorphism $U:PX\to E$ and define
\begin{equation}\label{eq:finiteprojection}
 N_E(x):=\max\{\norm{UPx}_E,\norm{(I-P)x}_X\}.
\end{equation}
With this norm, the map
\[
 X_{N_E}\to E\oplus_\infty\ker P,\quad
 x\longmapsto(UPx,(I-P)x)
\]
is a surjective isometry with inverse $(y,z)\mapsto U^{-1}y+z$. Indeed, $PU^{-1}y=U^{-1}y$ and $Pz=0$
for $z\in\ker P$. Moreover,
\begin{align*}
 N_E(x)&\leq\max\{\norm{UP},\norm{I-P}\}\norm{x}_X,\\
 \norm{x}_X&\leq\norm{U^{-1}}\norm{UPx}_E+\norm{(I-P)x}_X
 \leq(\norm{U^{-1}}+1)N_E(x).
\end{align*}
Thus $N_E\in\cN(X)$. The canonical inclusion and projection are
\[
 i:E\to X_{N_E},\quad i(y):=U^{-1}y,\quad
 \pi:X_{N_E}\to E,\quad\pi(x):=UPx.
\]
For every bi-Lipschitz bijection $h:X_{N_E}\to X$, the maps
\begin{equation}\label{eq:transferprojection}
 u:=h\circ i,\quad v:=\pi\circ h^{-1}
\end{equation}
satisfy
\[
 v\circ u=\pi\circ i=\Id_E,\quad
 \Lip(u)\Lip(v)\leq\Lip(h)\Lip(h^{-1}),
\]
since $\norm{i}=\norm\pi=1$. Here surjectivity of $h$ ensures that $v$ is defined on all of $X$.

Taking $E=\ell_1^n$ will allow us to apply the cotype inequality in $X^*$ to a linear image of $\ell_\infty^n$.

\Needspace{14\baselineskip}
\begin{corollary}\label{cor:dualcotype}
Let $X$ be an infinite-dimensional Banach space. If $X^*$ has cotype $q<\infty$, then
\[
 d_{\mathrm L}(X,X_{N_{\ell_1^n}})
       \geq \frac{n^{\frac{1}{q}}}{C_q(X^*)}\quad(n\geq1).
\]
In particular, $R_{\mathrm L}(X)=\infty$.
\end{corollary}

\Needspace{4\baselineskip}
\begin{proof}
Fix $n\geq1$, put $E:=\ell_1^n$ and let $D>d_{\mathrm L}(X,X_{N_E})$.
Choose a bi-Lipschitz bijection $h:X_{N_E}\to X$ with $\dist(h)<D$.
Let $i$ and $\pi$ be the canonical inclusion and projection for $E=\ell_1^n$
in $X_{N_E}$, so that $i(y)=U^{-1}y$ and $\pi(x)=UPx$. For $u=h\circ i$ and
$v=\pi\circ h^{-1}$ we have
\[
 v\circ u\byeq{eq:transferprojection}{=}\pi\circ h^{-1}\circ h\circ i=\Id_E,\qquad
 \Lip(u)\Lip(v)\leq\Lip(h)\Lip(h^{-1})<D.
\]

Lemma~\ref{lem:finitefactor} requires a separable intermediate space containing $u(E)$.
To retain the cotype constant of $X^*$, we choose a subspace of $X$ whose dual embeds
linearly and isometrically into $X^*$. In fact, $Y:=\spancl u(E)$ is separable since $E$ is
finite dimensional and $u$ is continuous. Applying the theorem of Sims
and Yost (see \cite[Theorem~1.2]{Ab}) to the separable subspaces
$Y\subseteq X$ and $\{0\}\subseteq X^*$, we obtain a closed separable
subspace $Z$ of $X$ containing $Y$ and a linear extension operator
$J:Z^*\to X^*$ satisfying
\[
 (Jz^*)|_Z=z^*,\quad \norm{Jz^*}=\norm{z^*}\quad(z^*\in Z^*).
\]
When $X$ is separable, we can take $Z=X$ and $J=\Id_{X^*}$.

Since $u(E)\subseteq Z$, the maps $u:E\to Z$ and $v|_Z$ satisfy
$(v|_Z)\circ u=\Id_E$ and $\Lip(u)\Lip(v|_Z)\leq\Lip(u)\Lip(v)<D$.
Take any increasing sequence of finite-dimensional subspaces with dense union in $Z$.
Lemma~\ref{lem:finitefactor} gives a factorization
\[
 E\xrightarrow{A}\ell_2^m(Z)\xrightarrow{B}E,\quad
 BA=\Id_E,\quad \norm{A}\norm{B}<D.
\]
We take adjoints to obtain a linear embedding of $E^*=\ell_\infty^n$
and then use the extension operator $J$ to pass from $Z^*$ to $X^*$.
Under the isometric identification $(\ell_2^m(Z))^*=\ell_2^m(Z^*)$
via the pairing $\sum_{i=1}^m z_i^*(z_i)$, define
\[
 J_m\big((z_i^*)_{i=1}^m\big):=(Jz_i^*)_{i=1}^m,\quad
 T:=J_m B^*:\ell_\infty^n\to\ell_2^m(X^*).
\]
Since $\sum_i\norm{Jz_i^*}^2=\sum_i\norm{z_i^*}^2$, $J_m$ is a linear isometry. Hence
$\norm{Tx}=\norm{B^*x}$ and $\norm{T}=\norm{B^*}=\norm{B}$. Since $A^*B^*=\Id_{E^*}$,
for every $x\in E^*=\ell_\infty^n$ we have
\[
 \norm{x}_\infty=\norm{A^*B^*x}_\infty
 \leq\norm{A}\norm{B^*x}=\norm{A}\norm{Tx}\leq\norm{A}\norm{B}\norm{x}_\infty.
\]
The range of $T$ lies in $\ell_2^m(X^*)$, which admits the same cotype constant $C_q(X^*)$.
Indeed, for any finite family $z_i=(z_{ij})_{j=1}^m$ in this space,
\begin{align*}
 \left(\sum_i\norm{z_i}^q\right)^{\frac{2}{q}} \leq&\sum_{j=1}^m\left(\sum_i\norm{z_{ij}}^q\right)^{\frac{2}{q}}\\
 \leq& C_q(X^*)^2\sum_{j=1}^m\mathbb E
       \left\|\sum_i\varepsilon_i z_{ij}\right\|^2\\
 =& C_q(X^*)^2\,\mathbb E
       \left\|\sum_i\varepsilon_i z_i\right\|^2.
\end{align*}
For the first inequality, put $v_j=(\norm{z_{ij}}^2)_i$. Since $q/2\geq1$, Minkowski's inequality gives
\[
 \Big(\sum_i\norm{z_i}^q\Big)^{2/q}
 =\Big\|\sum_{j=1}^m v_j\Big\|_{\ell_{q/2}}
 \leq\sum_{j=1}^m\norm{v_j}_{\ell_{q/2}}
 =\sum_{j=1}^m\Big(\sum_i\norm{z_{ij}}^q\Big)^{2/q}.
\]
For the second inequality, apply the cotype inequality in $X^*$ to $(z_{ij})_i$ for each
$j$ and square both sides. The last equality follows by interchanging the finite sum and
the expectation, using the same signs $\varepsilon_i$ for all $j$.

We now apply this cotype estimate to $z_i:=Te_i$ for $1\le i\le n$.
Taking $x=e_i$ in $\norm{x}_\infty\leq\norm{A}\norm{Tx}$ gives the
lower bound for each $\norm{z_i}$. For the signed sum we use
$\norm{\varepsilon}_\infty=1$ for $\varepsilon=(\varepsilon_i)_{i=1}^n$
and $\norm{T}=\norm{B}$. Thus
\[
 \norm{z_i}\geq\frac{1}{\norm{A}},\quad
 \left\|\sum_i\varepsilon_i z_i\right\|
 =\norm{T\varepsilon}\leq\norm{T}\leq\norm{B}
\]
for every choice of signs. Applying the cotype inequality just proved, we have
\begin{align*}
 \frac{n^{\frac{1}{q}}}{\norm{A}}
 &\leq\left(\sum_{i=1}^n\norm{Te_i}^q\right)^{\frac{1}{q}}\\
 &\leq C_q(X^*)\left(\mathbb E_\varepsilon\norm{T\varepsilon}^2\right)^{\frac{1}{2}}
 \leq C_q(X^*)\norm{B}.
\end{align*}
Thus $n^{1/q}/C_q(X^*)\leq\norm{A}\norm{B}<D$. Letting $D\downarrow d_{\mathrm L}(X,X_{N_{\ell_1^n}})$
gives
\[
 R_{\mathrm L}(X)\byeq{eq:radius}{\geq}d_{\mathrm L}(X,X_{N_{\ell_1^n}})
 \geq\frac{n^{\frac{1}{q}}}{C_q(X^*)}\quad(n\geq1).
\]
The right-hand side tends to infinity with $n$, so $R_{\mathrm L}(X)=\infty$.
This completes the proof of Corollary~\ref{cor:dualcotype}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Local unconditional structure}

We next apply the same factorization argument to spaces with local
unconditional structure. We use the following formulation of the
notion introduced by Gordon and Lewis \cite[Section~3]{GL}
(see \cite[Section~2.3]{Acu}).
Recall that a basis $(w_l)_{l=1}^d$ is
$1$-unconditional if
\[
 \left\|\sum_{l=1}^d \sigma_l t_l w_l\right\|
 =\left\|\sum_{l=1}^d t_l w_l\right\|
 \quad(t_l\in\R,\ \sigma_l\in\{-1,1\}).
\]
We call $C$ admissible for $X$ if, for each finite-dimensional subspace $F\subseteq X$, there are a
finite-dimensional space $U$ with a $1$-unconditional basis and linear maps
\[
 F\xrightarrow{a}U\xrightarrow{b}X,\quad
 ba x=x\quad(x\in F),\quad \norm{a}\norm{b}\leq C.
\]
We say that $X$ has local unconditional structure if it admits a finite admissible constant. This
property is invariant under isomorphisms. Indeed, for an isomorphism $S:X\to Y$ and a
finite-dimensional subspace $G\subseteq Y$, take $F=S^{-1}G$. Then
\[
 (Sb)(aS^{-1}|_G)y=y\quad(y\in G),\quad
 \norm{Sb}\norm{aS^{-1}|_G}\leq C\norm{S}\norm{S^{-1}}.
\]
Every Banach lattice has local unconditional structure \cite[Section~2.3]{Acu}. The property passes to
complemented subspaces. In fact, if $P:X\to X$ is a bounded projection and $F\subseteq PX$ is finite
dimensional, then
\[
 (Pb)a x=Px=x\quad(x\in F),\quad
 \norm{a}\norm{Pb}\leq C\norm{P}.
\]

For $n=2^r$, $r\in\N\cup\{0\}$, let $E_n$ denote the space of real $n\times n$ matrices with the operator norm
\[
 \norm{x}_{E_n}:=\sup_{\norm{v}_2\leq1}\norm{xv}_2.
\]
The infimum of the admissible constants for $E_n$ is of order
$\sqrt n$. Indeed, let $C$ be admissible. Taking $F=E_n$ in the
definition above, choose a factorization of $\Id_{E_n}$ through a
space with unconditional basis constant $1$ such that
$\norm{a}\norm{b}\le C$. Thus the product of the two operator norms
and the basis constant is at most $C$, hence strictly
less than $C+\varepsilon$ for every $\varepsilon>0$. By restriction of
the first operator to each subspace of $E_n$, the local unconditional
constant of Gordon and Lewis is therefore at most $C$. Their lower
estimate \cite[Theorem~5.1]{GL} for $p=\infty$ gives
$C\geq c\sqrt n$, where $c>0$ is an absolute constant. For the reverse estimate, equip
the same matrix space with the Hilbert--Schmidt norm. Its matrix
units form an orthonormal basis and, writing $(e_j)_{j=1}^n$ for the
canonical basis of $\ell_2^n$, we have
\[
 \norm{x}_{E_n}\leq \norm{x}_{\mathrm{HS}}
 =\Big(\sum_{j=1}^n\norm{xe_j}_2^2\Big)^{1/2}
 \leq\sqrt n\,\norm{x}_{E_n}.
\]
The first inequality follows by applying the Cauchy--Schwarz inequality
to $xv=\sum_j v_j xe_j$ for $\norm{v}_2\leq1$. Thus the identity factors
through this Hilbert space with the product of the two operator norms
at most $\sqrt n$. Restricting the first map to
any subspace of $E_n$ shows that $\sqrt n$ is admissible.
We now prove a trace estimate over the reals to obtain an explicit
constant in the lower bound for the Lipschitz distance.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:trace}
Let $U$ be a finite-dimensional Banach space with a $1$-unconditional basis. For any two linear
operators $A:E_n\to U$ and $B:U\to E_n$, we have
\[
             |\tr(BA)|\leq9n^{\frac{3}{2}}\norm{A}\norm{B}.
\]
Here the trace is taken on the $n^2$-dimensional space $E_n$.
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Let $\varepsilon_1,\ldots,\varepsilon_n,\delta_1,\ldots,\delta_n$ be $2n$ independent
symmetric signs. For a real $n\times n$ matrix $c$, put
\[
 Z_c:=\sum_{i,j}c_{ij}\varepsilon_i\delta_j,\quad
 |c|_2:=\Big(\sum_{i,j}c_{ij}^2\Big)^{\frac{1}{2}}.
\]
We claim that the mean absolute value of the bilinear form $Z_c$ satisfies
\begin{equation}\label{eq:chaos}
                   |c|_2\leq3\,\mathbb E|Z_c|.
\end{equation}
By independence and symmetry,
\[
 \mathbb E Z_c^2
 =\sum_{i,j,k,l}c_{ij}c_{kl}\,
    \mathbb E(\varepsilon_i\varepsilon_k)\mathbb E(\delta_j\delta_l)
 =\sum_{i,j}c_{ij}^2=|c|_2^2.
\]
For the fourth moment, first consider a single family of signs. In the expansion of
$\big(\sum_i t_i\varepsilon_i\big)^4$ a term has nonzero expectation only if each index occurs an
even number of times. Thus, for real scalars $t_i$,
\[
 \mathbb E_\varepsilon\Big|\sum_i t_i\varepsilon_i\Big|^4
 =\sum_i t_i^4+6\sum_{i<j}t_i^2t_j^2
 \leq3\Big(\sum_i t_i^2\Big)^2.
\]
Now put $t_i:=\sum_j c_{ij}\delta_j$. Conditional on the signs
$\delta_j$, the coefficients $t_i$ are fixed. We apply the fourth-moment
estimate to the sum in $\varepsilon$ and then average over $\delta$ to obtain
\begin{align*}
 \mathbb E|Z_c|^4
 &=\mathbb E_\delta\mathbb E_\varepsilon\Big|\sum_i t_i\varepsilon_i\Big|^4
 \leq3\mathbb E_\delta\left(\sum_i t_i^2\right)^2\\
 &\leq3\left(\sum_i(\mathbb E_\delta t_i^4)^{\frac{1}{2}}\right)^2
 \leq9|c|_2^4.
\end{align*}
For the second inequality we applied the triangle inequality in
$L_2$ to the functions $t_i^2$ of $\delta$. For the last inequality
we apply the fourth-moment estimate once more, this time to each row
$(c_{ij})_j$ and the signs $\delta_j$. This gives
\[
 (\mathbb E_\delta t_i^4)^{\frac{1}{2}}\leq\sqrt3\sum_j c_{ij}^2.
\]
By H\"older's inequality with exponents $3/2$ and $3$,
\begin{align*}
 |c|_2^2&=\mathbb E\big(|Z_c|^{\frac{2}{3}}|Z_c|^{\frac{4}{3}}\big)\\
 &\leq(\mathbb E|Z_c|)^{\frac{2}{3}}(\mathbb E|Z_c|^4)^{\frac{1}{3}}
 \leq(\mathbb E|Z_c|)^{\frac{2}{3}}(9|c|_2^4)^{\frac{1}{3}}.
\end{align*}
If $c\ne0$, we cube both sides and divide by $|c|_2^4$ to obtain $|c|_2^2\leq9(\mathbb E|Z_c|)^2$. This
proves \eqref{eq:chaos}, which also holds for $c=0$.

We now use \eqref{eq:chaos} to estimate the trace of $BA$. First we
write $BA$ as a sum of rank-one operators. Let $(w_l)$
be the given basis of $U$, with coordinate functionals $(w_l^*)$. For each $l$, define
the matrices $a_l$ and $b_l$ by
\[
 w_l^*(Ax)=\sum_{i,j}(a_l)_{ij}x_{ij},\quad b_l=Bw_l.
\]
Expanding $Ax$ in the basis $(w_l)$ gives $BAx=\sum_l w_l^*(Ax)b_l$.
Thus $\tr(BA)$ is the sum of the traces of the maps
$x\mapsto w_l^*(Ax)b_l$. The trace of the $l$th operator is
\[
 (w_l^*\circ A)(b_l)=\sum_{i,j}(a_l)_{ij}(b_l)_{ij}.
\]
Hence, by the Cauchy--Schwarz inequality,
\[
 |\tr(BA)|=\left|\sum_l w_l^*(Ab_l)\right|
                   \leq\sum_l |a_l|_2\,|b_l|_2.
\]
The two factors $|a_l|_2$ and $|b_l|_2$ require different normalizations in \eqref{eq:chaos}.
For the first, since $n$ is a power of two, choose an $n\times n$ sign matrix $H$ with
$HH^{\mathsf T}=nI$. Indeed, starting with
$(1)$, double the order at each step by
\[
 H\longmapsto
 \begin{pmatrix}H&H\\ H&-H\end{pmatrix}.
\]
The product of the displayed block matrix with its transpose is
\[
 \begin{pmatrix}2HH^{\mathsf T}&0\\0&2HH^{\mathsf T}\end{pmatrix}
 =2nI_{2n}
\]
when $H$ has order $n$. Define independent random matrices
\[
 P_{ij}:=n^{-\frac{1}{2}}\varepsilon_i H_{ij}\delta_j,
 \quad Q_{ij}:=n^{-1}\varepsilon'_i\delta'_j
\]
using an independent copy of the two families of signs. Multiplying the rows and columns of $n^{-1/2}H$
by signs preserves orthogonality, so $\norm{P}_{E_n}=1$. For the functional
$\phi_Q(x)=\sum_{i,j}Q_{ij}x_{ij}$, let $u:=n^{-1/2}\varepsilon'$ and $v:=n^{-1/2}\delta'$. As
$\norm{u}_2=\norm{v}_2=1$, we have
\[
 \phi_Q(x)=\langle xv,u\rangle,\quad
 |\phi_Q(x)|\leq\norm{x}_{E_n},\quad
 \phi_Q(uv^{\mathsf T})=1=\norm{uv^{\mathsf T}}_{E_n}.
\]
Thus $\norm{\phi_Q}=1$. Since $|H_{ij}|=1$, the matrix $c=((a_l)_{ij}H_{ij})_{i,j}$
has $|c|_2=|a_l|_2$ and $Z_c=\sqrt n\,w_l^*(AP)$. For $b_l$ use the primed signs
and write $Z'_{b_l}:=\sum_{i,j}(b_l)_{ij}\varepsilon'_i\delta'_j=n\phi_Q(b_l)$. Thus
\begin{align*}
 |a_l|_2&\byeq{eq:chaos}{\leq}3\,\mathbb E|Z_c|
       =3\sqrt n\,\mathbb E|w_l^*(AP)|,\\
 |b_l|_2&\byeq{eq:chaos}{\leq}3\,\mathbb E|Z'_{b_l}|
       =3n\,\mathbb E|\phi_Q(b_l)|.
\end{align*}
For each realization, choose signs $\sigma_l$ so that $\sigma_l w_l^*(AP)\phi_Q(b_l)\geq0$ for all $l$.
By $1$-unconditionality,
\[
 \left\|\sum_l\sigma_l w_l^*(AP)w_l\right\|
 =\norm{AP}\leq\norm{A}.
\]
Consequently,
\[
 \sum_l |w_l^*(AP)|\,|\phi_Q(b_l)|
 =\phi_Q\left(B\sum_l\sigma_l w_l^*(AP)w_l\right)
 \leq\norm{B}\norm{A}.
\]
For each $l$, the random variable $w_l^*(AP)$ depends only on the unprimed signs and
$\phi_Q(b_l)$ only on the primed signs. Independence therefore gives
\[
 \mathbb E|w_l^*(AP)|\,\mathbb E|\phi_Q(b_l)|
 =\mathbb E\big(|w_l^*(AP)|\,|\phi_Q(b_l)|\big).
\]
In the Cauchy--Schwarz bound for $|\tr(BA)|$, we substitute the estimates
for $|a_l|_2$ and $|b_l|_2$ obtained from \eqref{eq:chaos}. Independence
allows us to take a single expectation, to which we apply the pointwise
bound from $1$-unconditionality. We obtain
\begin{align*}
 |\tr(BA)|&\leq 9n^{\frac{3}{2}}\sum_l
    \mathbb E|w_l^*(AP)|\,\mathbb E|\phi_Q(b_l)|\\
  &=9n^{\frac{3}{2}}\,\mathbb E\sum_l |w_l^*(AP)|\,|\phi_Q(b_l)|\\
  &\leq 9n^{\frac{3}{2}}\norm{A}\norm{B}.
\end{align*}
This completes the proof of Lemma~\ref{lem:trace}.
\end{proof}

We can now estimate the Lipschitz distance for the norms associated with $E_n$. Local unconditional
structure will allow us to apply Lemma~\ref{lem:trace} to a factorization of $\Id_{E_n}$.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:diamGL}
Let $X$ be an infinite-dimensional Banach space with Gordon--Lewis local unconditional structure and
admissible constant $C$. Then the norms in \eqref{eq:finiteprojection} associated with $E_n$ satisfy
\begin{equation}\label{eq:diamGL}
 d_{\mathrm L}(X,X_{N_{E_n}})\geq\frac{\sqrt n}{9C}
              \quad(n=2^r,\ r\in\N\cup\{0\}).
\end{equation}
In particular, $R_{\mathrm L}(X)=\infty$.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}
Fix $n=2^r$. For any $D>d_{\mathrm L}(X,X_{N_{E_n}})$, choose a bi-Lipschitz bijection
$h:X_{N_{E_n}}\to X$ with $\dist(h)<D$. Taking $E=E_n$ in
\eqref{eq:transferprojection}, put $u=h\circ i:E_n\to X$ and
$v=\pi\circ h^{-1}:X\to E_n$. Then
\[
 v\circ u\byeq{eq:transferprojection}{=}\pi\circ h^{-1}\circ h\circ i=\Id_{E_n},\qquad
 \Lip(u)\Lip(v)\leq\Lip(h)\Lip(h^{-1})<D.
\]

Lemma~\ref{lem:finitefactor} applies to a separable subspace $Z$ of $X$ containing $u(E_n)$.
For the trace estimate we need, in addition, an increasing sequence of finite-dimensional
subspaces $F_j$ with dense union in $Z$ such that the inclusions $F_j\hookrightarrow Z$
factor through spaces with $1$-unconditional bases with the same bound $C$.

Since $E_n$ is separable and $u$ is continuous and one-to-one, choose a dense sequence
$(x_j)$ in $u(E_n)$ with $x_1\ne0$. Set $F_1:=\operatorname{span}\{x_1\}$.
Given $F_j$, use the admissibility of $C$ to factor its inclusion into $X$ through a finite-dimensional
space $U_j$ with a $1$-unconditional basis. Since $x_1\in F_j$, the first factor is nonzero. If $a$ and
$b$ are the two factors, replacing them by $a/\norm{a}$ and $\norm{a}b$ preserves their composition and
the product of their norms. Thus we may write
\[
 F_j\xrightarrow{a_j}U_j\xrightarrow{b_j}X,\quad
 b_ja_jx=x\quad(x\in F_j),\quad
 \norm{a_j}=1,\quad\norm{b_j}\leq C.
\]
Define
\[
 F_{j+1}=\operatorname{span}\bigl(F_j\cup b_j(U_j)\cup\{x_{j+1}\}\bigr),
 \quad Z=\overline{\bigcup_j F_j}.
\]
Each $F_{j+1}$ is finite dimensional, and the spaces $F_j$ are increasing. Thus $Z$ is separable. Since
$x_j\in F_j$ and $(x_j)$ is dense in $u(E_n)$, we have $u(E_n)\subseteq Z$. Moreover,
$b_j(U_j)\subseteq F_{j+1}\subseteq Z$ for every $j$, so each $b_j$ may be regarded as an operator into
$Z$ without changing its norm.

Since $(v|_Z)\circ u=\Id_{E_n}$ and $\Lip(u)\Lip(v|_Z)<D$, Lemma~\ref{lem:finitefactor},
applied to $u:E_n\to Z$ and $v|_Z$ with the sequence $(F_j)$, gives $m,j$ and a factorization
\[
 E_n\xrightarrow{A}\ell_2^m(Z)\xrightarrow{B}E_n,\quad
 BA=\Id_{E_n},\quad \norm{A}\norm{B}<D,\quad
 A(E_n)\subseteq\ell_2^m(F_j).
\]
The range condition allows us to apply $a_j$ to every coordinate of $Ax$.
Let $\widetilde a_j$ and $\widetilde b_j$ act coordinatewise by $a_j$ and $b_j$, respectively, so that
\[
 \ell_2^m(F_j)\xrightarrow{\widetilde a_j}
 \ell_2^m(U_j)\xrightarrow{\widetilde b_j}\ell_2^m(Z).
\]
For $x=(x_i)\in\ell_2^m(F_j)$ and $y=(y_i)\in\ell_2^m(U_j)$,
\begin{align*}
 \widetilde b_j\widetilde a_jx=&(b_ja_jx_i)_i=x,\\
 \norm{\widetilde a_j x}^2=&\sum_i\norm{a_jx_i}^2\leq\norm{x}^2,\\
 \norm{\widetilde b_j y}^2=&\sum_i\norm{b_jy_i}^2\leq C^2\norm{y}^2.
\end{align*}
Testing on the vectors $(x_1,0,\ldots,0)$ with $x_1\in F_j$ gives
$\norm{\widetilde a_j}=\norm{a_j}=1$. Since $A(E_n)\subseteq\ell_2^m(F_j)$
and $b_ja_j$ is the inclusion of $F_j$ into $Z$, we have
$\widetilde b_j\widetilde a_jAx=Ax$ for every $x\in E_n$. We can
therefore insert these two operators between $A$ and $B$ to obtain
\begin{align*}
 (B\widetilde b_j)(\widetilde a_j A)&=B(\widetilde b_j\widetilde a_j)A=BA=\Id_{E_n},\\
 \norm{B\widetilde b_j}\,\norm{\widetilde a_j A}
 &\leq\norm{B}\norm{\widetilde b_j}\norm{\widetilde a_j}\norm{A}
 \leq C\norm{B}\norm{A}<CD.
\end{align*}
Let $(w_l)$ be the $1$-unconditional basis of $U_j$. For any scalars $\alpha_{il}$ and signs $\sigma_{il}$,
\[
 \sum_{i=1}^m\Big\|\sum_l\sigma_{il}\alpha_{il}w_l\Big\|^2
 =\sum_{i=1}^m\Big\|\sum_l\alpha_{il}w_l\Big\|^2.
\]
Thus the concatenated basis of $\ell_2^m(U_j)$ is $1$-unconditional. Applying
Lemma~\ref{lem:trace} to $\widetilde a_j A$ and $B\widetilde b_j$, and using
$\dim E_n=n^2$, gives
\begin{align*}
 n^2&=\tr(\Id_{E_n})=\left|\tr\big((B\widetilde b_j)(\widetilde a_j A)\big)\right|\\
 &\leq9n^{\frac{3}{2}}\norm{\widetilde a_j A}\,\norm{B\widetilde b_j}
 \leq9n^{\frac{3}{2}}CD.
\end{align*}
Dividing by $9n^{3/2}C$ gives $\sqrt n/(9C)\leq D$. Letting
$D\downarrow d_{\mathrm L}(X,X_{N_{E_n}})$, we conclude that
\[
 R_{\mathrm L}(X)\byeq{eq:radius}{\geq} d_{\mathrm L}(X,X_{N_{E_n}})
                  \geq\frac{\sqrt n}{9C}.
\]
This proves \eqref{eq:diamGL}. Since $n=2^r$ and $C$ is independent of $r$, we have $R_{\mathrm L}(X)=\infty$.
This completes the proof of Theorem~\ref{thm:diamGL}.
\end{proof}

\Needspace{38\baselineskip}
\section*{AI Declaration}
During the preparation of this work, the authors used OpenAI Codex
to assist with language editing and the refinement of mathematical
arguments. The authors take full responsibility for the content of
this paper.

\end{document}